\documentclass[11pt]{article}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem,microtype,xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={1-Dollo Persistent Phylogeny with Hereditary Loss Constraints},
  pdfauthor={Qian Peng and Peiwei Wu}
}
\setlist[enumerate]{leftmargin=*,itemsep=3pt,topsep=5pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\emp}{\varnothing}
\newcommand{\YES}{\textsc{yes}}
\newcommand{\NO}{\textsc{no}}
\DeclareMathOperator{\Close}{Close}

\title{1-Dollo Persistent Phylogeny with\\Hereditary Loss Constraints}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 12, 2026; expanded December 25, 2026}

\begin{document}
\maketitle

\begin{abstract}
For a complete $n\times m$ binary matrix with a specified root and a
nonempty downward-closed family of allowed loss sets for each
initially inactive character, we deterministically decide 1-Dollo
feasibility and construct a tree on success using
$O(m)$ membership queries, $O(nm\min\{n,m\})$ additional
word-RAM time and $O(nm)$ words. The query bound is tight for
deterministic decision even on three rows. Given a row order with
at most two runs of ones per inactive column, the additional time is
$O(nm)$, optimal for deterministic dense-input decision. One
unrestricted reconstruction supplies such an order on every feasible
input.

A loss set records the observations below a loss edge. The rules
extend entrywise eligibility by allowing, for example, either of
two zeros below the loss while forbidding both together. On a feasible
instance a prescribed hierarchy extends exactly when propagating its
forced events produces neither crossing clades nor a forbidden loss.
Every unforced loss can be kept within its old set. For a zero root
we also classify every fixed nonempty downward-closed relation on
tuples of loss sizes.
Recognition is polynomial when the rule reduces to individual upper
bounds and pairwise prohibitions on simultaneous nonempty losses.
Every other rule gives NP-completeness even on disjoint tuples. In
particular, a shared sum bound on two columns changes from polynomial
at one to NP-complete at every fixed bound of two or more.
\end{abstract}

\section{Introduction}\label{sec:intro}

A zero in an observed character can have two histories. The sample
may lie outside the subtree rooted at the gain, or it
may descend from a subsequent loss. Suppose two samples are eligible
for the second explanation but at most one of them may use it.
Marking eligible entries cannot express this restriction. We ask
how much information about permissible losses is needed to fit all
columns to the same tree, and what changes when two columns share
a restriction.

\subsection{Loss sets and query complexity}

Let $U$ index the $n$ rows of a complete binary matrix with $m$ columns.
The \emph{support} $S_i\subseteq U$ consists of the rows with a one in
column $i$. A rooted \emph{1-Dollo persistent phylogeny} starts at a
specified binary vector, by default all zero. Each edge changes one bit.
Over the whole tree an initially inactive character has at most one
gain and at most one subsequent loss below it. An initially active
character can only be lost, at most once. Each row labels a vertex with
its state vector, possibly the root or an internal vertex. Several rows
may label the same vertex. Other vertices may have arbitrary states
consistent with the events. Requiring distinct taxon leaves on unchanged
edges gives the same decision problem by attachment and contraction.

The \emph{loss set} $B_i$ consists of the observed rows below the loss
edge, or is empty if there is no loss. For each initially inactive
character we allow a nonempty family
$\mathcal L_i\subseteq 2^{U\setminus S_i}$ satisfying
\[
       B'\subseteq B\in\mathcal L_i\quad\Longrightarrow\quad B'\in\mathcal L_i.
\]
Each family is given by a membership oracle. One query
specifies one column and one subset of its zero rows. The unrestricted problem allows
all subsets. For an initially active character the loss set is fixed at
$U\setminus S_i$.

\begin{theorem}\label{thm:main}
For $n,m\ge1$, rooted binary 1-Dollo phylogeny with hereditary loss
constraints admits deterministic recognition and reconstruction with
\[
 O(m)\ \text{queries},\qquad O(nmh)\ \text{additional time},\qquad
 O(nm)\ \text{words},\qquad h=\min\{n,m\}.
\]
The algorithm commits without backtracking and returns a tree with at
most $2m$ edges on success. Even decision with an all-zero root and three
rows requires $\Omega(m)$ queries in the deterministic worst case.
In particular, unrestricted rooted 1-Dollo recognition belongs to $\mathbf P$.
\end{theorem}

We use a deterministic word RAM with $\Theta(\log(n+m+2))$
bits per word, sufficient for array indices and polynomial counts.
The dense input stores one entry per word. Preparing each $n$-bit
query vector counts towards running time. The oracle's own storage
and evaluation are excluded. We output the root state, a parent
index and a signed event for each non-root vertex, and one vertex
index per row. If either dimension is zero the root alone suffices.

With an order having at most two runs of ones per initially inactive
column, the additional work drops to $O(nm)$
(Theorem~\ref{thm:linear}). A depth-first traversal of any unrestricted
zero-root tree for those columns supplies the order. Thus one can also
obtain linear overhead from scratch by invoking the unrooted
reconstruction theorem of~\cite[Theorem~1]{companion} once.
Theorem~\ref{thm:main} and the supplied-order bound are self-contained.

\subsection{Which shared constraints are tractable?}

Write $\ell_i=|B_i|$. An individual bound on $\ell_i$ fits
Theorem~\ref{thm:main}. A bound $\ell_i+\ell_j\le 1$ also has a
useful interpretation. Each size is at most one, and at least one
of the two columns must be lossless. Increasing the budget to two
permits the split $(1,1)$ and excludes $(2,1)$. That single distinction
can transmit a choice of color in a graph.

To state the general boundary, fix $r\ge 1$ and a nonempty
downward-closed relation $R\subseteq\mathbb Z_{\ge 0}^{r}$, with the
coordinatewise order. An input consists of a complete matrix with
zero root and a list of ordered $r$-tuples of distinct column indices.
Each tuple $(i_1,\ldots,i_r)$ requires
$(\ell_{i_1},\ldots,\ell_{i_r})\in R$. Tuples may overlap, and $R$
need not be symmetric. A \emph{minimal forbidden vector} is a vector
outside $R$ all of whose strictly smaller vectors belong to $R$.
Write $e_j$ for the $j$th unit vector.

\begin{theorem}[Fixed relations on loss sizes]\label{thm:rules}
Recognition is in $\mathbf P$ if every minimal forbidden vector has
one of the forms
\[
              t e_j\quad(t\ge1),\qquad e_j+e_k\quad(j\ne k).
\]
For every other fixed $R$, recognition is NP-complete even when the
tuples partition the columns. In these hard instances the sizes and
multiplicities of supports are bounded by constants depending only
on $R$, and a tree exists if the constraints are dropped.
\end{theorem}

The two allowed forms forbid, respectively, a loss of size at least
$t$ and two simultaneous nonempty losses. For example, requiring
at most one nonempty loss in a group of any fixed size is tractable.
Requiring at most two in a triple is already hard, even with a
separate cap of one per column. The theorem concerns fixed rules.
For a single downward-closed rule given by a membership oracle on
the whole size vector, even the number of queries can be exponential
(Section~\ref{sec:jointoracle}).

\subsection{Why a local test suffices}

A clade consists of the observations below a vertex, including
observations placed there. Each nonempty support is a gain clade
minus a possibly empty loss clade. A prescribed clade overlapping
a support without containing it or being contained in it fixes both
events. They can in turn force other events. This is a necessary
test even if we know nothing about the loss rules beyond their
answers on forced losses.

The converse is what allows an algorithm to commit to a clade.
Assume the columns alone admit a solution. After successful
propagation we locate each nonempty unforced support at its smallest
enclosing clade. For each old event we keep just the whole children
of that clade contained in the event.
The same operation works for all columns there, so no new crossing
is introduced. Both events can shrink, yet their difference stays
fixed. Consequently every unforced loss remains legal
(Theorem~\ref{thm:extension}).

Two features of this argument drive the algorithms. First, we need
only a test, without the old solution used to justify it.
Sections~\ref{sec:components}--\ref{sec:algorithm} illustrate this
with an elementary algorithm for unrestricted losses.
Section~\ref{sec:oracle} reduces the choice to at most three clades.
Trying all three to completion could squander queries on a single
bad choice. We limit each trial's work and charge the cost to
the clades and columns settled by the winner.
Second, each forced event descends from a single prescription.
Hence on a feasible instance a collection of lossless requests
extends if each request and each pair extend. This gives precisely
the compatibility clauses needed for the polynomial side of
Theorem~\ref{thm:rules}. Section~\ref{sec:rules} proves hardness
by realizing the forbidden vectors on small disjoint row sets.

\subsection{Relation to earlier work}

Goldberg et al.~\cite[\S7(iii)]{goldberg} ask about binary
$(1,2)$-phylogeny. Give the ones at most one connected region and the
zeros at most two, with arbitrary ancestral vectors. In the presence
of a designated all-zero taxon, rooting there gives each character at
most one entrance into its one-region. Each exit creates a new
zero-region besides the root region. Subdivide multichange edges and
contract unchanged edges. Conversely a zero-root persistent tree
satisfies these bounds and admits the extra taxon at its root.

The directed character chain $0\to1\to2$ of generalized cladistic
compatibility~\cite{cladistic} distinguishes a zero before gain from a
zero after loss. The ordinary observations allow $\{1\}$ and $\{0,2\}$.
On a single branch from the zero root this gives the consecutive-ones
criterion, since zeros before and after an interval of ones may take
states 0 and 2. Feng and El-Kebir~\cite[Theorems~1 and~2]{dolphyin}
use this criterion and recursively decompose branching trees into
linear pieces.

The paired columns of Bonizzoni et al.~\cite[Theorems~1 and~2 of the
preprint]{paired} encode gains and losses and lead to their red-black
reduction criterion. Gusfield~\cite[Theorem~1.2 and \S3 of the
preprint]{gusfield} gave a sufficient condition using galled trees and
an integer programming formulation. Bonizzoni et al.~\cite{maximal}
gave a polynomial algorithm for maximal graphs, in which distinct
supports are incomparable, with a bound of $O(n^3m^2)$ at the end of
\S5 of their preprint.

The general-graph preprint~\cite[\S8]{general} argues that after one
safe source is realized, the next safe source is unique. A four-row
counterexample and a six-row example with two nonempty reducible
continuations appear in Appendix~\ref{sec:uniqueness}.
Appendices~\ref{sec:search}--\ref{sec:layers} distinguish the lists
suggested by the pseudocode and the surrounding text. We prove
completeness for one precise retry rule and exponential branching
without memoization, even on realizable inputs. These conclusions
concern the specified searches. They do not apply to the algorithm
for maximal graphs in~\cite{maximal}.

Independently and contemporaneously, Mislan~\cite{mislan} derived
the forcing rule, extension test and pairwise criterion for unrestricted
losses by successive grafts, and searched over unions of siblings.
He also treats mixtures including two independent gains.
A graft that expands a representative to its entire block can enlarge
a loss. For instance, take support $\{1,2\}$ with old loss
$\{3\}$. Expanding row 3 to the block $\{3,4\}$ would turn this
loss into $\{3,4\}$, even though the support is unchanged. This matters even for a bound of one on the loss size.

Bonizzoni et al.~\cite{constrained} forbid persistence at specified
zero entries and treat, in particular, matrices with edgeless conflict
graph. Their constraint is $B_i\subseteq O_i$ for a fixed set of
eligible zeros. Vu-Le~\cite[Theorem~2]{vule} restores a column
compatible with every support by shrinking event sets. Our companion
paper~\cite[Theorem~2, Lemma~16 and \S4]{companion} gives linear-time
algorithms for one-sided cell restrictions and proves hardness for
mixed pre-gain and post-loss requirements. Its pre-gain extension
lemma already implies the containment step here by fixing the allowed
zeros to an old witness's losses on the unforced columns. We give a
direct set proof in Section~\ref{sec:closure}.

The connected unions, short candidate lists and geometric trial
budgets build on~\cite{companion}. The new issue is to find a witness
without knowing which zeros are jointly eligible. We allow, for
instance, simultaneous bounds $|B_i\cap G|\le b_{iG}$ for overlapping
groups $G$. We count oracle calls even on abandoned trials and allow
distinct rules on repeated supports. The classification of shared
size constraints addresses a different source of dependence, between
columns whose losses must occur on the same tree.

\section{Event sets and restriction}\label{sec:events}

Two sets $D,S$ \emph{cross} if $D\cap S$, $D\setminus S$ and
$S\setminus D$ are all nonempty. A family is \emph{laminar} if it has no
crossing pair. We say that two sets are compatible if they do not cross.
We allow $U$, singletons and coincident event sets. The empty set
denotes an omitted event.

\begin{lemma}[Paired columns {\cite{paired}}]\label{lem:pairs}
For unrestricted losses a zero-root tree exists if and only if there are sets
$B_i\subseteq U\setminus S_i$ such that, with $A_i=S_i\cup B_i$,
all the $A_i,B_i$ form a laminar family. These sets yield a tree with
at most $2m$ edges.
\end{lemma}

\begin{proof}
Fix a placement of the rows in a witnessing tree. Take $A_i$ and $B_i$
to be the row sets below the gain and loss edges, respectively. Use the
empty set for a missing edge. The loss is below the gain, so
$S_i=A_i\setminus B_i$. Two edges are comparable by ancestry or have
disjoint descendant sets.

Conversely, set both events of an empty support to $\emp$, which only
deletes constraints. Order the distinct nonempty event sets by inclusion.
Attach each to its smallest strict superset, placing an artificial zero
root above the maximal sets. The parent is well defined since all strict
supersets of a nonempty member form a chain. Replace the incoming edge
of each set by a path with one edge per event on that set. For nonempty
$S_i$ a nonempty $B_i$ is strictly below $A_i$. Thus events for one set
can be ordered arbitrarily, even when their signs differ.

Place each row at the end of the path for the smallest event set
containing it, or at the root if there is none. Its path from the root
contains precisely the events whose sets contain the row. This realizes
all states, including repeated rows, using at most two edges per character.
\end{proof}

The paired columns are the indicators of $A_i,B_i$. A positive entry
gives $(1,0)$, and a zero gives either $(0,0)$ or $(1,1)$. Two completed
columns cross precisely when the patterns $10,01,11$ all occur. The
zero root supplies $00$ even when the matrix has no such row on these
columns. Requiring all four patterns among the observations would change
the test.

For an indexed family $\cF$ of supports with their loss rules and a
family $\cQ$ of prescribed sets, write $\Phi(\cF,\cQ)$ if
$B_i\in\mathcal L_i$ can be chosen so that
\[
          \cQ\ \cup\ \{S_i\cup B_i,B_i:i\in\cF\}
                  \quad\text{is laminar}.
\]
Here $i\in\cF$ ranges over the column indices, including repetitions.
When all subsets are allowed we also identify $\cF$ with the supports
themselves. The proof of Lemma~\ref{lem:pairs} applies verbatim with
the loss tests, since $\emp\in\mathcal L_i$.
For prescriptions alone, $\Phi(\cF,\cQ)$ expresses compatibility with
a laminar hierarchy. A prescribed set need not occur as the descendant
set of a vertex once edges without events are contracted. For instance,
with two rows and no characters either singleton can be prescribed,
although the event tree consists only of the root.

An initially active character contributes its zero set $D$ to $\cQ$
and supplies an actual event whenever $D\ne\emp$. Start its bit at one
and place its unique loss on the incoming path for $D$, including when
$D=U$. If $D=\emp$ no loss is needed. With unrestricted losses, duplicate supports can be solved
once and their event labels copied onto the same paths.

\paragraph{Restriction.}
One may delete characters or requirements and restrict to any row set
$W\subseteq U$. Intersect each retained set with $W$. Containment and
disjointness persist, and
$(A_i\cap W)\setminus(B_i\cap W)=S_i\cap W$. This applies even when
the original witness used gains extending outside $W$. A restricted
loss remains legal by heredity. We query on original row indices.

\section{Extension by laminar closure}\label{sec:closure}

If $D=\{2,3,4\}$ is required and $S=\{1,2\}$, a gain containing
rows 1 and 2 must contain all of $D$. The loss must remove rows 3 and 4
together. Extending that loss outside $D$ would make it cross $D$ at
once, since row 2 must survive.

\begin{lemma}[Forcing rule]\label{lem:force}
If $D\in\cQ$ and $S_i$ crosses $D$, every witness to
$\Phi(\cF,\cQ)$ has
\begin{equation}\label{eq:force}
            A_i=D\cup S_i,\qquad B_i=D\setminus S_i .
\end{equation}
\end{lemma}

\begin{proof}
The gain meets $D$ and contains a point outside it, so $D\subseteq A_i$.
The loss contains $D\setminus S_i$ and misses $D\cap S_i$. Both sets
are nonempty, hence laminarity forces $B_i\subseteq D$.
Now $B_i\cap S_i=\emp$ and $A_i=S_i\cup B_i$ give the two equalities.
\end{proof}

\paragraph{The closure procedure.}
Start $\Close(\cF,\cQ)$ with the distinct nonempty members of $\cQ$.
Fail if two cross. Process each member $D$ once against every support.
For each crossing with $S_i$, fail if $D\setminus S_i\notin\mathcal L_i$.
Otherwise insert the two sets in~\eqref{eq:force}, skipping
duplicates and failing immediately if an insertion crosses a member
already present. Process the new sets as well. Return the resulting
family when no set remains to be processed. A support serves as a test
in this procedure and need not itself be a clade.

For $n\geq 1$ a laminar family has at most $2n-1$ distinct nonempty
members. Adjoin $U$ and all singletons. The inclusion tree then has $n$
leaves and each internal node has at least two children. Thus at most
$2n-1$ distinct insertions, including the initial sets, can succeed.
Lemma~\ref{lem:force} implies inductively that every inserted set is
necessary given the original requirements.

The extension problem has a useful asymmetry. A support crossing the
closure has no choice of events. For every other support we can change
an old solution without adding a single row to either event.

\begin{theorem}[Extension by laminar closure]\label{thm:extension}
For an indexed family $\cF$ with hereditary loss constraints and any
prescriptions $\cQ$,
\begin{equation}\label{eq:extension}
 \Phi(\cF,\cQ)
 \quad\Longleftrightarrow\quad
 \Phi(\cF,\emp)\ \text{ and }\ \Close(\cF,\cQ)\text{ succeeds}.
\end{equation}
Given any witness on the right, the new event sets of each character
whose support crosses no member of the closure can be chosen inside
its respective old event sets.
\end{theorem}

\begin{proof}
Necessity follows by forgetting $\cQ$ and applying Lemma~\ref{lem:force}
at every insertion. For sufficiency fix a witness to $\Phi(\cF,\emp)$.
Adjoin $U$ and the singletons to the successful closure to obtain a
hierarchy $\cH$. They cross no support. Empty supports can use empty
pairs, which also settles $U=\emp$.

If $S_i$ crosses some $D\in\cH$, take the pair in~\eqref{eq:force}.
Both sets belong to $\cH$ and the loss passed its test. Any other
crossing clade gives the same pair by Lemma~\ref{lem:force} applied
to this one character and the hierarchy.

For every remaining nonempty $S_i$ take the smallest $H\in\cH$
containing it. If $S_i=H$, take $(H,\emp)$. Otherwise the maximal
proper members inside $H$, its children, partition $H$. A child
meeting $S_i$ lies in $S_i$, since crossing is excluded and a child
containing $S_i$ contradicts minimality. Thus $S_i$ is a union of
children.

For all characters assigned to $H$ with $S_i\subsetneq H$ apply the
same map to both old events,
\[
     I_H(E)=\bigcup\{C:C\text{ is a child of }H,\ C\subseteq E\}.
\]
This map preserves inclusions and disjointness and only deletes rows.
It need not preserve arbitrary differences. Here, however, every child
is either inside $S_i$ or disjoint from it. On a disjoint child the
old gain and loss agree, and on an included child the gain is full and
the loss empty. Hence
\[
       I_H(A_i)\setminus I_H(B_i)=S_i,\qquad
       I_H(B_i)\subseteq B_i\in\mathcal L_i .
\]
The new losses are legal by heredity. Events at disjoint nodes are
disjoint. Events at a strict descendant lie inside one child that each
event at the ancestor contains or misses entirely. All are compatible
with $\cH$, which already contains every forced pair.
\end{proof}

With empty prescriptions closure always succeeds, so the feasibility
hypothesis in~\eqref{eq:extension} is essential. One can also deduce sufficiency from~\cite[Lemma~16]{companion}.
Set the forced pairs aside. On each remaining column forbid the gain
at every zero outside its old loss. The old witness meets these
pre-gain pins, and prescribing the entire closed hierarchy creates
no crossing with the remaining supports. The one-sided lemma therefore
preserves the pins. Restore the forced pairs, already in the hierarchy.
The pins in this deduction depend on a witness. The extension test
needs no access to that witness.

Since each forcing
step uses just one old clade, it also follows that on a feasible input
a family of clades extends if each subfamily of size at most two
extends. Indeed the union of the individual closures is closed, all
its loss tests pass, and any crossing would already occur for two
seeds. This extends the unrestricted observation
of~\cite{mislan}.

\paragraph{Where heredity enters.}
Write $124$ for $\{1,2,4\}$ when row indices are single digits. On four
rows take $S_1=12$, $S_2=13$, with permitted losses
$\{\emp,34\}$ and $\{\emp,4\}$, respectively. The pairs
$(1234,34),(134,4)$ work. Prescribing $123$ triggers no crossing.
Yet either nonempty loss would make an event cross $123$, and with
both losses empty the gains cross. Here only the first family fails
heredity. Even allowing the empty loss everywhere does not suffice.

\section{Components and red-black reduction}\label{sec:components}

We first consider unrestricted losses. Sections~\ref{sec:components}
and~\ref{sec:algorithm} give a direct proof of polynomial recognition
in this case, including initially active characters.

Use a hypergraph on the remaining rows. Its black edges are the nonempty
pending supports, and its red edges are the nonempty required loss sets.
The incidence graph is the red-black graph. In particular the red
neighbors of an active character are the rows \emph{lacking} it.
Write $W$ for the row set of a component. Isolated rows impose no further
conditions. A character of either color is universal in its component
when its edge equals $W$.

\begin{lemma}[Component rules]\label{lem:components}
The following rules hold for feasibility.
\begin{enumerate}[label=\textup{(\roman*)}]
\item An instance is feasible exactly when each component is feasible.
\item A red edge equal to $W$ may be deleted. A black edge equal to $W$
may be assigned $(W,\emp)$ and deleted.
\item In a component with an edge and no universal red edge, every
local solution has a black character with gain set $W$.
\item Requiring a chosen black character $i$ to have gain $W$ is
equivalent to deleting its support and adding the red edge
$W\setminus S_i$, omitting an empty edge.
\end{enumerate}
\end{lemma}

\begin{proof}
For (i) restrict a witness to each component. Conversely take the union
of local witnesses, whose sets in different components are disjoint.
For (ii) work on the row set $W$ before any resulting split. The set
$W$ is compatible with every local set, so it can always be restored,
as can the pair $(W,\emp)$.

For (iii) take the maximal distinct sets among local gains and red edges.
They are pairwise disjoint and cover $W$. Every input edge lies in one
of them. Two or more maximal sets would therefore disconnect the
component. The sole maximal set is $W$, and by hypothesis it is a gain.
For (iv) subtraction determines the loss. Conversely restore the gain
$W$ above a local solution satisfying that loss requirement.
\end{proof}

\begin{corollary}[Successful reduction {\cite{paired}}]\label{cor:reduce}
Starting with the supports black, a successful red-black reduction
exists exactly when a persistent tree exists. The same holds with the
zero sets of initially active characters present as red edges.
\end{corollary}

\begin{proof}
Realizing a black character replaces its incidences by red incidences
to its complementary rows in the \emph{current} component. This is
Lemma~\ref{lem:components}(iv). A free red character spans its component,
so (ii) permits deletion, recording the one loss on that set. A red
character with no incident edges needs no loss. By (i)--(iii), in a
feasible graph we can delete a free edge or realize a gain from a local
solution. Each step removes a pending gain or a remaining loss, so this
exhausts the graph. Conversely start with the empty solutions and undo
the steps. Parts (i), (ii) and (iv) restore compatible events at each
step. Lemma~\ref{lem:pairs} constructs the tree.
\end{proof}

In the 2012 formulation~\cite[Definition~2 and \S4 of the preprint]{paired},
black universals can remain in the order while free red vertices are
removed. In the cleanup convention used below for
\cite[Definitions~9 and~12]{general}, we also realize black universals
eagerly and remove isolates. Free red vertices are always tested in
their own current components, including newly separated components.
Part (ii) shows that these conventions give the same existence criterion.
The equivalence concerns the existence of a successful order. Different
orders can fail or yield different trees.

\section{Choosing a spanning gain}\label{sec:algorithm}

In a component $W$, the trial for $S$ proposes the pair
$(W,W\setminus S)$. Its first set is automatically compatible with
every local event. Test the second set against the old requirements
and \emph{all} pending supports of the component, including those strictly
contained in other supports. We keep only the actual outstanding losses
between trials. The additional clades found during propagation may be
discarded.

\begin{center}
\setlength{\fboxsep}{8pt}
\fbox{\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\small
\textbf{Recognition by laminar closure}\par
\begin{enumerate}[label=\arabic*.,leftmargin=2.4em,itemsep=2pt,topsep=4pt]
\item Let $P$ contain the distinct nonempty supports of initially inactive characters.
\item Let $R$ contain the distinct nonempty zero sets of initially active characters.
\item If two sets in $R$ cross, return \NO.
\item \textbf{While} $P\ne\emp$ \textbf{do}
\item \quad Choose a component $W$ of $P\cup R$ containing a pending support.
\item \quad Let $\cF$ and $\cQ$ be the members of $P$ and $R$, respectively, in $W$.
\item \quad If $W\in\cQ$, remove $W$ from $R$ and restart at line 4.
\item \quad \textbf{For each} $S\in\cF$ in any fixed order \textbf{do}
\item \qquad Set $D\gets W\setminus S$.
\item \qquad \textbf{If} $\Close(\cF,\cQ\cup\{D\})$ succeeds \textbf{then}
\item \qquad\quad Record $(W,D)$ for $S$ and its copies, and delete $S$ from $P$.
\item \qquad\quad If $D\ne\emp$, insert $D$ into $R$.
\item \qquad\quad Restart at line 4.
\item \quad Return \NO\ if all trials failed.
\item Return \YES\ and construct the tree from the recorded events.
\end{enumerate}
\end{minipage}}
\end{center}

Record the initially prescribed losses at initialization and give each
empty inactive support the empty pair. One set in $R$ can stand for
several losses. Removing it from $R$ leaves all event records intact.
When $P$ is empty, the remaining red sets are laminar and can be
cleared from the outside in.

\begin{proof}[Correctness and cost of the component algorithm]
\emph{Completeness.}
Suppose the current instance is feasible. Deleting a universal red
edge preserves feasibility by Lemma~\ref{lem:components}. Otherwise a
local solution has a black gain $W$ by part (iii) of that lemma. Its
loss is a clade of that solution, so the corresponding trial passes by
necessity in Theorem~\ref{thm:extension}.

Consider \emph{any} passing trial, possibly for a different character.
Forgetting the red sets shows $\Phi(\cF,\emp)$. Theorem~\ref{thm:extension}
now gives a solution with every old requirement and the proposed $D$.
In that solution replace the tested character's pair by $(W,D)$.
Both sets are compatible with every other event, and their difference
is $S$. Part (iv) of Lemma~\ref{lem:components} makes the updated
instance feasible. Thus every committed choice preserves feasibility
and the algorithm accepts every feasible input.

\emph{Soundness.}
Suppose the algorithm accepts. Initially the red family passed the
crossing test. Each new red edge passed that test in its component, and
distinct components are disjoint. Consequently the final red family
is laminar. Undo the operations using Lemma~\ref{lem:components}.
Every recorded gain was an entire component when chosen. The operations
only split components, so every later edge is contained in that gain
or disjoint from it. The required loss was retained until it could be
removed as a universal set or left in the terminal family. Reversal
therefore restores the recorded pairs themselves as a laminar
certificate. Lemma~\ref{lem:pairs} and its initially active variant
construct the tree, with at most $2m$ edges.

\emph{Time and space.}
Use incidence vectors of length $n$ and deterministic lists. There are
at most $m$ gain commitments and $m$ red removals, charging each
insertion, including a reinsertion, to a separate loss. Growing one
component from a pending edge takes $O(n^2m)$ time by scanning the lists
until the row set stops growing. At most $n$ scans can enlarge it.
Only iterations that commit a gain or reject make trials. Each such
iteration uses at most the number of remaining pending supports, giving
at most $m^2$ trials in total.

The initial red compatibility check and duplicate elimination cost
$O(nm^2)$. Thereafter at most $2n-1$ distinct nonempty requirements
coexist. A trial processes $O(n)$ sets against at most $m$ supports,
with at most two attempted insertions per test. Comparing one proposed
set with the whole current family takes $O(n^2)$ time, including duplicate
detection. Initializing a trial from the compatible list and checking
its proposed loss fits the same budget. Thus a trial takes $O(n^3m)$
time. Inclusion comparisons for reconstruction take $O(nm^2)$ time,
including assignment of the rows. The total is $O(n^3m^3)$.
The input and event records take $O(nm)$ space, and a single closure
list and its queue use $O(n^2)$ more. For each distinct event set we
retain only its smallest strict superset, if any, during reconstruction.
The root state vector, a parent index and signed event for each non-root
vertex, and one vertex index per row occupy $O(m+n)$ words. Storing an
$m$-bit state at every vertex could take $\Theta(m^2)$ bits. With the
compact representation the working space and output together use
$O(nm+n^2)$ words for $n,m\geq 1$. If either dimension is zero, the
root alone suffices.
\end{proof}

\paragraph{Why propagation must continue.}
On five rows take, in order,
\[
                         12,\quad 13,\quad 124,\quad 145.
\]
Trying $124$ as a full gain requires $35$. Testing $35$ against the
supports adds $135,5$ from $13$ and $1345,3$ from $145$. All five
required sets are compatible. Now $12$ crosses the new clade $135$,
forcing the gain $1235$, which crosses $1345$. The trial fails, although
the matrix is feasible. Losses $45,245,5,2$ in column order give a
witness. The second sweep is what prevents the algorithm from committing
to the wrong gain.

\section{Recognition with a linear number of loss queries}\label{sec:oracle}

Testing all possible spanning gains is unnecessary. We shall grow a
hierarchy, keeping the forced pairs after each successful trial.
Many columns can force the same two clades. To bound the number of
queries we must therefore count both clades added and columns settled.

\subsection{The current hierarchy}\label{sec:current}

Group identical input rows into classes, even if the oracles distinguish
their indices. This is safe. In a witness replace each event by the
union of all classes wholly contained in it. The calculation for $I_H$
in Theorem~\ref{thm:extension} applies to this partition of $U$.
Every support is recovered, no loss grows, and every initially
active loss is unchanged. Queries below always use the original rows
in the selected classes.

There are at most $2m+1$ classes on a feasible input, by the edge bound.
Reject a larger number. Make the classes the leaves of the hierarchy,
starting with them and $U$. Insert the nonempty losses of initially
active characters and run closure. Give empty inactive supports the empty pair. Whenever a crossing forces a pair, test the loss, insert
both sets and record the pair. A forbidden loss or an incompatible
insertion fails the closure. Retire a column once its pair has been recorded. Call
the remaining initially inactive columns \emph{live}. Any later clade
compatible with a recorded pair either
does not cross the support or forces exactly that pair. Indeed, the recorded
pair together with the enlarged hierarchy witnesses the one-column
instance, so Lemma~\ref{lem:force} applies. Thus tests against
retired columns are redundant.

After a successful closure every live support is compatible with the
hierarchy. A support that is a node can be retired with empty loss.
Each other support belongs at its smallest enclosing node $H$ and is
a union of at least two but not all of its children. A union of
children can cross live supports only at this node. At an ancestor it
lies inside one child, and at a descendant it contains or misses the
entire node.

In any completion respecting the hierarchy, the gain of a live
support $S\subsetneq H$ assigned here lies in $H$. Otherwise it strictly
contains $H$ and the loss crosses $H$. Moreover the gain meets at
least two children, so it is a union of children, as is the loss.
If $S$ misses just one child $C$, the only possible pairs are
$(H,C)$ and $(S,\emp)$. Ask whether $C$ is allowed. If it is, record
the first pair. If it is not, insert the compulsory clade $S$ and
record the second pair, propagating any new constraints.

\subsection{Finding a short list of refinements}\label{sec:offers}

Identify the $d$ children of the current node with a set $V$.
A subset of $V$ denotes the union of the corresponding row blocks.
A proper refinement is a union of between 2 and $d-1$ children.
The following version of the three-candidate argument
of~\cite[\S4]{companion} stops a connected growth process as soon as
at most one child is missing. Only connected unions are needed.

\paragraph{Connected unions.}
In a fixed witnessing hierarchy the union of intersecting differences
$A\setminus B$ and $G\setminus J$ is again a clade difference, allowing
empty loss. Indeed assume $G\subseteq A$, since the gains intersect.
If $G\setminus J$ misses $B$, the first difference already contains the
second. Otherwise $G$ meets $B$ and has a point outside it, so
$B\subseteq G$. The union is then $A\setminus(B\cap J)$, and the
intersection is empty or the smaller loss. Induction gives the same
conclusion for any sequence in which each new support meets
the preceding union. No loss rule is imposed on such a union.

\paragraph{The list.}
Take all live supports at $H$ after dealing with the one-child
complements above. Assume some remain, each of size between 2 and
$d-2$ on $V$. If the support hypergraph on $V$ is disconnected,
including isolated children, offer just one component containing an
edge. It is a proper refinement crossing no live support and therefore
passes closure.

Otherwise start with any live support at this node. Repeatedly add a
support meeting and enlarging the current union, stopping when the
union first has size at least $d-1$. Write $R$ for the preceding union
and $K$ for the last support. Offer
\begin{equation}\label{eq:offers}
             V\setminus R,\qquad V\setminus K,\qquad
             R\cup K\quad\text{if }R\cup K\ne V .
\end{equation}
All listed sets are proper refinements, since both $R$ and $K$
have size between $2$ and $d-2$. In any solution respecting the current
hierarchy, $R$ and $K$ are clade differences on the children by the
preceding argument. Their gains meet and the larger contains $R\cup K$.
If it is proper, it equals $R\cup K$ since at most one child is missing.
If it is $V$, its loss is one of the first two candidates. Hence at
least one trial must pass on a feasible instance.

\paragraph{Preserving feasibility.}
Try adding a candidate and closing against the live columns. Keep the
first successful closure, with all its recorded pairs. If none succeeds,
reject. Whenever the current instance is feasible,
forgetting the current requirements gives a witness for the live
columns alone. Theorem~\ref{thm:extension} reapplies all current
requirements together with the proposed clade, since the old hierarchy
is already closed and the trial processes all new clades. All previously recorded pairs are already in the hierarchy and
can be restored, even if the new witness used different events for those
columns. Conversely a rejected compulsory insertion or exhaustion of
the list rules out a solution at that step. Each successful refinement
adds a node, and each retirement fixes a legal pair. At termination
discard auxiliary clades and construct the tree from the recorded
events by Lemma~\ref{lem:pairs}. This proves correctness for any order
of successful trials.

\begin{center}
\setlength{\fboxsep}{7pt}
\fbox{\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\small
\textbf{Recognition with loss queries}\par
\begin{enumerate}[leftmargin=2em,itemsep=1pt,topsep=3pt]
\item Group equal rows and check their count. Initialize as in Section~\ref{sec:current}.
\item While any column is live, take one and find its least container $H$.
\item \quad Scan live columns at $H$. For each $S=H$, record $(H,\emp)$ and retire it.
\item \quad For each support missing only child $C$, query the loss $C$.
\item \qquad If allowed, record $(H,C)$ and retire the column.
\item \qquad Otherwise retire it with $(S,\emp)$, insert $S$, close and restart at line 2.
\item \quad If no live column remains at $H$, restart at line 2.
\item \quad Try the refinements of Section~\ref{sec:offers} on copies, with the budgets below.
\item \quad Keep the first successful copy, including retirements. Reject if all fail.
\item Construct the tree from the records. Any failed compulsory closure rejects.
\end{enumerate}
\end{minipage}}
\end{center}

\subsection{Paying for trials}\label{sec:cost}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
A binary trie groups the input rows in $O(nm)$ time and words.
Thereafter at most $\min(n,2m+1)\le3h$ classes remain, so every
compatible hierarchy has $O(h)$ nodes. Store each set as a length-$n$
vector. Insertion attempts, including duplicate detection and the
update of inclusion parents, take $O(nh)$ time each. For a new set
find its smallest strict superset and reparent the children contained
in it. Queue each new clade once for a scan of all live columns,
costing $O(nm)$ per scan. On a crossing, retire the column as soon
as its loss is approved and both insertions succeed, before processing
another queued clade. Thus the extra work per such column is $O(nh)$
plus one query.

Here are details of the work between refinements. First choose any live
support and find its least container $H$ in $O(nh)$ time. Scan the
columns once for that node, restarting after any compulsory insertion.
Label each row of $H$ by its child in $O(nh)$ time. A live support is
assigned here exactly when it lies in $H$ and meets two or more children,
with equality to $H$ handled separately. If $H$ is a leaf, just retire
the equal supports. For an internal node this pass also builds the
incidence lists on the children in $O(nm)$ time. A graph traversal
from a support yields a component and the growth order
in~\eqref{eq:offers}, ignoring steps adding nothing. A pass without an insertion exhausts
its node. No live support can move to another old node, since its
least container stays fixed or becomes a new node. Thus there are $O(h)$ passes,
including passes interrupted by insertions. All preliminary, compulsory
and final operations together take $O(nmh)$ time and $O(m)$ queries.
For reconstruction, match each event to one of the $O(h)$ nodes,
suppress unused nodes and assign each row to its smallest remaining
container or the root.

For a trial charge $m$ units to start, $m$ per new clade, and $h$ per
forced column, including its query and both attempted insertions.
Charge before doing the work, also on a failing column. Each unit
covers $O(n)$ time, with the initial charge paying for a private copy
and the proposed insertion. One complete trial costs $O(mh)$ units
even on failure. The initial charge alone would not cover a long
failed trial at every step.

Give each of the at most three trials a budget of $m$ units. Stop a
trial before exceeding its budget. Discard failed trials and double
the budget for unfinished ones, restarting them deterministically
from the same hierarchy, until a success or exhaustion. For a winner
of cost $c$ the final budget is less than $2c$. Summing the geometric
series over all candidates costs $O(c)$ units. Over all winners the
initial and clade charges total $O(mh)$ because each win adds a clade
and there are $O(h)$ clades. The column charges total $O(hm)$ since
retirements are permanent. A terminal unsuccessful round costs another
$O(mh)$ by the same doubling argument. Each query used in these trials
costs at least $h$ units, so even repeated queries total $O(m)$.
The time is $O(nmh)$ and a constant number of copies use $O(nm)$ words.

For the lower bound take one character of support $23$ with only
the empty loss allowed, and $m-1$ characters of support $12$ on
three rows. The clade $23$ forces loss $3$ for every copy of $12$.
Allowing this singleton for all copies gives a solution. Disallowing
it for any one copy destroys all solutions. An algorithm
missing even one copy receives identical answers on these two inputs.
Thus it must query each copy on the feasible input.
\end{proof}

For example, to minimize the largest number of observations below
any loss, test $|B_i|\le b$ and check the initially active losses
directly. Binary search on $0,\ldots,n$ uses $O(\log(n+1))$ recognition
runs, including the test for feasibility at $b=n$. The objective counts affected observations per loss.

\section{Linear overhead from a row order}\label{sec:intervals}

We use the two-interval observation and sparse graph of~\cite[\S4]{companion}.
We need only one prefix of a growth order and find it by halving.

\begin{theorem}\label{thm:linear}
Given an order of the rows in which every initially inactive support
is a union of at most two intervals, Theorem~\ref{thm:main} holds with
$O(nm)$ additional time. For arbitrary inputs it suffices to make one
additional call to unrestricted zero-root reconstruction on the
initially inactive columns.
\end{theorem}

\begin{proof}
If the unrestricted call rejects, no solution exists. Otherwise list
observations in depth-first order, visiting a vertex's own observations
on entry. Each gain is an interval, as is the loss it contains.
Their difference has at most two runs. The order need not describe any
solution of the constrained problem. Retain its ranks and the endpoints
of each support, obtainable by a dense scan. The scan also checks a supplied order. A failed check only invalidates that order. With no inactive columns take any order.
To extract the order, bucket rows by their placement vertices and
edges by parent. Each row and edge is visited once, so the traversal
costs $O(n+m)$ for the compact tree.

\paragraph{Updating clades.}
Keep the row classes of Section~\ref{sec:oracle}, with their original
indices. For a proposed union of classes, mark its leaves and count
marked leaves below each node in postorder. A partially marked node
that does not contain all marks crosses the proposal. Otherwise locate
the smallest node containing all marks. It either equals the proposed
set or has a collection of fully marked children to group under the
new node. Empty sets are omitted. This takes $O(n)$ time per attempt.
Store clade vectors once, with events referring to their nodes.
For a new clade compute prefix sums of its row indicators in rank order.
Two interval sums give its intersection size with each support and
hence a crossing test in constant time. A scan costs $O(n+m)$.
Forming a forced pair and preparing its query take $O(n)$ additional
time. All clades used here are unions of classes since the supports
and initial prescriptions are.

\paragraph{Choosing candidates.}
In $O(n)$ time locate the smallest container $H$ of one live support
by counting marked leaves as above. Use prefix sums for $H$ to
identify the live supports inside it. Order its children by the minimum
rank in each, using a scan of row ranks. On this list of representatives
each support induces at most two intervals. A prefix count of
representatives converts their endpoints in constant time per support.
For a strict subset of $H$, hitting at least two representatives is
equivalent to meeting at least two children, since a live support
meeting two children contains both in full. Such a support projects
exactly. The projected intervals reveal a single missing position
in constant time. An array indexed by position stores its child, and
the query vector is prepared in $O(n)$ time. Handle equality and leaf
nodes as in Section~\ref{sec:cost}.

For the remaining supports build a graph on the ordered children.
Connect consecutive positions of each run and join the first positions
of the two runs of any two-run support. Keep a covering support as
label on each edge. Only one label is needed per consecutive pair.
In a scan, keep the run with furthest right endpoint among those
starting at or before the current position, using buckets by left
endpoint. This constructs the graph in $O(n+m)$ time. It preserves
components because each support induces a connected graph and each
edge lies in its label. If connected, traverse from a vertex of any
support. List that support first and append the label of each discovery
edge. Each appended label meets the preceding union at the previously visited
endpoint, and the list covers all $d$ children. Redundant steps do
not affect the first prefix covering at least $d-1$ children.

\paragraph{Finding that prefix.}
Represent the runs of the list by half-open intervals on $[0,d)$
with integer endpoints. Tag each endpoint by its list index and
bucket-sort the events by position. Add permanent outer endpoints.
Give the gap between consecutive events weight equal to its length,
zero for ties. Seek the first index at which at most one unit of
weight remains uncovered.

Split the current index range into two consecutive halves. Sweep
the events, counting the intervals of the first half covering each
gap. If the weight left uncovered by this half is at most one,
discard the second half. Otherwise accept the first half permanently,
set the weights of the gaps it covers to zero and continue with the
second half. In either case delete discarded or accepted events and
add the weights of adjacent gaps when coalescing them. This preserves
the number of still uncovered positions tested by any prefix of the
surviving list, since none of its intervals has an endpoint inside a
merged gap. Each step is linear in the surviving list length, with
at most four events per index. Halving therefore costs linear time
in total. At the sole remaining index recover $K$ and compute the union $R$
of the earlier labels by one interval difference-array scan. This
gives~\eqref{eq:offers} in $O(n+m)$ time.

\paragraph{Total cost.}
Copy the tree links, column records and references to immutable vectors
in $O(n+m)$ time at a trial start. Use the doubling schedule with initial
budget $n+m$, charging $n+m$ per start and new clade, and $n$ per
forced column. Retain vector storage only for the base and a constant
number of trials. The $O(h)$ passes and winning refinements contribute
$O((n+m)h)$ for starts, scans and candidate selection. The $O(m)$
initial or compulsory attempts, forced columns in winners and
one-child queries cost $O(nm)$, counting each new clade scan separately
among the $O(h)$ scans. One final failure has the same bound. The
geometric estimate of Section~\ref{sec:cost} now gives $O(nm)$ work
including abandoned trials and $O(m)$ queries, since each trial
query is charged $n$ units. For output traverse
the hierarchy, passing down the last event vertex as in
Lemma~\ref{lem:pairs}. The class leaves supply all row placements.
\end{proof}

\paragraph{Using the companion algorithm.}
The unrooted reconstruction theorem of~\cite[Theorem~1]{companion}
with no prescribed splits gives the needed call in $O(nm)$ time and
space. Add an all-zero observation, root the returned tree there and
use the connected-region argument in Section~\ref{sec:intro}. A constant
zero column may be cleared throughout. Thus with that result the full
overhead is linear in the dense input size.

\paragraph{A dense-input lower bound.}
For $n\ge5$ and $m\ge4$, deterministic zero-root decision with
unrestricted losses needs at least \mbox{$(n-4)(m-3)$} cell probes.
Extend the three arms
$12,13,14$ by $m-3$ singleton gains at row 1 and place the extra rows
at the root. Flipping any entry in those columns at row $x\ge5$ gives
the four arms of Appendix~\ref{sec:boolean} by restriction. Each such
cell must be read on the feasible input. This remains true with the
identity order supplied. Every support on both inputs has size at
most two, so the order is valid in either case.

\section{Constraints on several loss sizes}\label{sec:rules}

We prove Theorem~\ref{thm:rules}. The rule $R$ is fixed, so it can be
specified by its minimal forbidden vectors. There are finitely many.
Indeed, any infinite sequence of nonnegative integers has an infinite
nondecreasing subsequence, obtained either from a recurring value or
by successive increases. Applying this observation one coordinate at
a time rules out an infinite antichain in fixed dimension. Every
forbidden vector dominates a minimal one by descent. Thus membership
can be checked by a constant number of comparisons.

\paragraph{From events to trees.}
A certificate gives the $nm$ loss bits. We check that losses occur
only on zeros, that the event sets are laminar and that each tuple
passes its test. Every tree gives such a certificate by taking the
actual descendant sets. Conversely, in Lemma~\ref{lem:pairs} we may
erase both events of any empty support and keep all other event sets.
The reconstructed tree thus has actual losses $B'_i\subseteq B_i$.
All joint tests still pass by downward closure. This proves membership
in NP and also justifies working with event sets for the joint oracle
in Section~\ref{sec:jointoracle}.

\subsection{Lossless requests and 2-SAT}\label{sec:requests}

Apply every unary prohibition $t e_j$ by bounding the corresponding
loss size by $t-1$. Keep the strongest bound on each column and
test the resulting independent constraints by Theorem~\ref{thm:main}.
Reject if this test fails. For the pair prohibitions introduce
a variable $z_i$ for each column. Setting $z_i$ true requests an empty
loss. For each prohibition $e_j+e_k$ on a tuple add
$z_{i_j}\lor z_{i_k}$.

Requesting empty losses on a collection of columns is equivalent to
prescribing their supports as clades. One direction follows from
$A_i=S_i$ for a lossless column. Conversely, if the supports are
compatible with the event sets, replace all the requested pairs by
$(S_i,\emp)$ simultaneously, using the prescribed hierarchy to see
that these replacements are mutually compatible.

For each $i$ compute the closure with the single seed $S_i$ and add
$\neg z_i$ if it fails. For two successful seeds add
$\neg z_i\lor\neg z_j$ precisely when their closures contain crossing
sets. By the pairwise criterion after Theorem~\ref{thm:extension},
the true requests in any satisfying assignment extend together.
The positive clauses then enforce every remaining prohibition.
Conversely, marking all lossless columns in a solution satisfies
the formula. This proves the polynomial side by 2-SAT. A tree can
be recovered by adding the requested supports as auxiliary active
losses, using Theorem~\ref{thm:main}, making the replacements above
and dropping the auxiliary characters. The same argument works
in the presence of independent hereditary rules on the columns. It uses
$O(m^2)$ membership queries in total, since in each of the $m$ closures
a column is retired on its first successful forcing test, as in
Section~\ref{sec:current}.

\subsection{How to use one forbidden vector}\label{sec:pin}

Fix a minimal forbidden vector $f$ outside the two tractable forms.
In the box $0\le x\le f$ the rule rejects just $f$, while it rejects
every $x\ge f$ anywhere. This lets us use one prohibition even if
the other minimal forbidden vectors are unknown. Our reductions
use ordered tuples that partition the columns. The order of the
coordinates below is just a naming convention, with the inverse
permutation used to write each tuple.

There are two useful observations about copies and disjoint blocks.

\begin{enumerate}
\item For constraints on loss sizes alone we may give all copies
of a support the same pair of events. In a solution choose a copy
with smallest loss size and reuse its pair on all copies. The new
event sets were already present and no size increases. This works
simultaneously for every support, by downward closure. Thus a support
can be used in several tuples by giving each occurrence a fresh column.
\item If different groups of supports use disjoint row blocks, we
can restrict their events to their own blocks and take the union.
Loss sizes only decrease, even on tuples spanning several blocks.
Conversely, any choices of local events satisfying the size constraints
together give a global witness.
\end{enumerate}

We will retain two or three positive coordinates of $f$ and arrange
that every other positive coordinate can attain its threshold when
needed. The following construction explains why different tuples need
never share a column.

\paragraph{A pair of supports.}
For $b\ge1$ take a private row $c$ and disjoint sets $L,M$ of $b$
other rows each. Use the two supports
\[
                  \{c\}\cup L,\qquad \{c\}\cup M .
\]
Their gains meet, so the larger gain contains the block. At least
one loss has size at least $b$. Either size pattern $(b,0)$ or
$(0,b)$ works. Give the larger gain the entire block and the other
gain its support, which contains the first loss.

\paragraph{Filling the other coordinates.}
Suppose a proposed test keeps $p$ positive coordinates with thresholds
$g_1,\ldots,g_p$. For each omitted positive coordinate $j$, make a
fresh pair as above with $b=f_j$. Write one full tuple for every
choice of one support from each such pair, keeping the proposed
supports in the retained positions. Fill each zero coordinate with a
fresh lossless support on two private rows. Every occurrence uses a
new column, including the copies in the retained positions.

After synchronizing copies, one tuple uses a large loss from every
omitted pair. Its existence rules out simultaneous sizes at least
$g_1,\ldots,g_p$ in the retained positions. Conversely, if the
retained sizes are at most these thresholds and one is strictly
smaller, choose $(f_j,0)$ on each omitted pair. Every tuple then
has vector at most $f$ and different from $f$. This argument also
covers no omitted positive coordinates, when we write one tuple.
There are at most $2^{r-p}$ tuples per test. We need no conclusion
about vectors incomparable with $f$.

For example, take $f=(3,0,2,1)$ and retain positions one and three.
Write two tuples, using opposite members of a unit pair in position
four and a private support in position two of each. If the retained
sizes reach 3 and 2, one tuple dominates $f$. Sizes 3 and 1 can
instead give $(3,0,1,1)$ and $(3,0,1,0)$, both allowed.

\subsection{A threshold of two or more}\label{sec:high}

Suppose some positive coordinate is $a\ge2$. Since $f$ is not
unary, we may retain this coordinate and a second one, $b\ge1$. The preceding construction lets
us prohibit simultaneous thresholds $(a,b)$. We reduce from
three-colorability of simple graphs of maximum degree four, which
is NP-hard even for planar graphs~\cite[Theorems~2.1--2.3]{gjs}.
Discard isolated vertices and add a disjoint edge to ensure a nonempty graph.

We need three supports from which any one can be selected by incurring
a loss of size $a$ on that support alone, with smaller losses on the
others. For $a=2$ the supports $12,13,14$ suffice. Replicating each
outer row equally works for even $a$. For odd $a$ we add a row
common to the first two supports and a row private to the third.
Each support then misses exactly one of the two additional rows.

\paragraph{The vertex block.}
Put $h=\lfloor a/2\rfloor$. Take a row $o$ and four disjoint sets
$X,Y,Z,P$, disjoint from $o$, with
\[
 |X|=|Y|=h,\qquad |Z|=a-h,\qquad |P|=a-2h .
\]
Write juxtaposition for union within the block, and use the supports
$S_1=oXP$, $S_2=oYP$, $S_3=oZ$. The three gains contain $o$ and
hence form a chain. Its largest member covers the block. Each support
misses exactly $a$ rows, so some loss has size at least $a$.
The table gives choices realizing each possible selected index.
\begin{center}
\begin{tabular}{@{}ccccccc@{}}
\toprule
Selected & $B_1$ & $B_2$ & $B_3$ & $|B_1|$ & $|B_2|$ & $|B_3|$\\
\midrule
1 & $YZ$ & $Z$ & $Y$ & $a$ & $a-h$ & $h$\\
2 & $Z$ & $XZ$ & $X$ & $a-h$ & $a$ & $h$\\
3 & $Y$ & $X$ & $XYP$ & $h$ & $h$ & $a$\\
\bottomrule
\end{tabular}
\end{center}
For the first row the two smaller gains are $oYPZ$ and $oYZ$.
Both contain $YZ$, whose two parts are the smaller losses.
The second row interchanges $X$ and $Y$. In the third row the two
smaller gains coincide at $oXYP$ and contain $XYP$, with disjoint
losses $Y,X$. Thus every row is a laminar certificate, including
when $P=\emp$.

\paragraph{The edge tests.}
Use a private vertex block at each vertex. For each edge $uv$ and
index $i\in\{1,2,3\}$ take a fresh pair of supports with parameter
$b$. Test the $i$th support of $u$ against the first member of the
pair and the $i$th support of $v$ against the second member, in
that order of roles. Fill other coordinates as in Section~\ref{sec:pin}.

In any solution synchronize copies. At each vertex choose as its
color any index with loss size at least $a$. Neighbors cannot choose
the same index, since at least one member of its edge pair has loss
size at least $b$. Conversely, take the table row of each vertex's
color. For every edge and index, at least one endpoint has loss
strictly below $a$. Give its partner loss size $b$ and the other
partner zero. Both tests pass by the box argument. The disjoint
blocks assemble to a tree.

\subsection{Three simultaneous positive losses}\label{sec:three}

It remains to handle $f$ with all positive entries equal to one
and at least three such entries. Retain three. On sizes zero and one
we can now require that at least one of three losses vanish.

Use the same graph problem. For each vertex $v$ and color $j$ make
a Boolean variable $x_{vj}$. Require one positive clause per vertex
and one negative clause per edge and color,
\[
       (x_{v1}\lor x_{v2}\lor x_{v3}),\qquad
       (\neg x_{uj}\lor\neg x_{vj}\lor\neg x_{vj}).
\]
Each clause in the second family repeats a literal on two copies. A coloring satisfies the clauses.
Conversely, the sets of true colors at adjacent vertices are disjoint
and every vertex has a true color.

Represent the two literals of each variable by a private pair of
supports with parameter one. Write one test per clause using its three
literal supports and fill the other coordinates. A truth assignment
can give loss zero to the true literal and loss one to the false
literal in every pair. A satisfied clause therefore passes its test. In the reverse direction synchronize copies.
Each clause has a zero loss, and the two literals of a variable cannot
both have zero loss. Set any literal with zero loss true, assigning
unconstrained variables arbitrarily. Every clause is satisfied.

In both reductions each block has constant size for fixed $R$. There
are $O(|V|+|E|)$ rows and columns before and after filling the tuples,
so even a dense output takes only quadratic size and construction
time. Each vertex support is used at most four times in the first
reduction before filling, and each literal at most eight times in the
second. The factor from filling is bounded in terms of $r$ alone.
All blocks have explicit local witnesses even without a coloring
when the rules are dropped. This proves Theorem~\ref{thm:rules}.

\subsection{Shared budgets}

\begin{corollary}[Pair budgets]\label{thm:joint}
Fix an integer $b\ge0$. For a complete matrix with zero root and a
graph on its columns, impose $|B_i|+|B_j|\le b$ on each edge $ij$.
Feasibility is decidable in polynomial time for $b\le1$ and is
NP-complete for every $b\ge2$. Hardness holds for a perfect matching
with each support occurring at most four times. At $b=2$ all supports
in the reduction have size two.
\end{corollary}

\begin{proof}
The minimal forbidden vectors have sum $b+1$. For $b=0$ they are
unary. For $b=1$ the only other vector is $(1,1)$. For $b\ge2$
choose $(2,b-1)$ in Section~\ref{sec:high}. The vertex block is
exactly $12,13,14$, the edge pairs have parameter $b-1$, and no
filling is needed. The two tests per edge and color use fresh
copies, so every column is paired exactly once. The vertex supports
have multiplicity at most four and the auxiliary supports are unique.
\end{proof}

\subsection{A single joint oracle}\label{sec:jointoracle}

If one membership oracle tests a nonempty downward-closed family of
vectors $(|B_i|)_{i=1}^m$ in the coordinatewise order, deterministic
decision can require $3^k$ queries on $4k$ rows and $3k$ distinct
columns. Use $k\ge1$ disjoint blocks, one triple $12,13,14$ per block.
After restriction to a block, if the gain of $12$ covers all four rows, its loss is
$34$. This crosses $13$ and $14$, forcing losses $4$ and $3$.
Some gain covers the block, and the other cases follow by symmetry.
Restriction thus gives a total loss size of at least $4k$.
All $3^k$ concatenations of permutations of $(2,1,1)$ occur by disjoint
union. Start with the oracle accepting precisely vectors of sum less
than $4k$. This is a negative instance. Adjoining any one of those
$3^k$ vectors preserves downward closure and gives a positive instance
differing at just that query. On the negative instance a deterministic
algorithm must ask them all.

\paragraph{Scope of verification.}
Lean~4 verifies hereditary extension, recognition and compact
reconstruction with a linear query bound. For pair budgets it verifies
the algorithm and reduction on laminar event certificates. The
tree interpretation above and the general fixed-relation
classification are analytic.
Appendices~\ref{sec:checks} and~\ref{sec:lean} describe the finite
checks and distinguish the formal cost model from the RAM analysis.

\section*{Author contributions and use of AI}
\begingroup\hyphenpenalty=10000
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, and take responsibility for the content of the paper. An AI assistant (Antigravity) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.
\par\endgroup

\appendix
\section{Safe sources after a realization}\label{sec:uniqueness}

In Appendices~\ref{sec:uniqueness}--\ref{sec:layers} and the projection tests in Appendix~\ref{sec:boolean} losses are unrestricted.
We now consider the general-graph argument in \cite[\S8]{general}.
All references to numbered definitions, remarks, propositions, theorems
and algorithms in that preprint use the
\href{https://arxiv.org/html/1611.01017v2}{HTML rendering of arXiv:1611.01017v2}
of June 16, 2025. The \href{https://arxiv.org/pdf/1611.01017v2}{PDF}
uses section-based numbering. Proposition~74, Algorithm~2 and Theorem~75
there appear as Proposition~8.1, Algorithm~8.1 and Theorem~8.2,
respectively. In the PDF the paragraph on the degenerate shortcut
precedes the floated pseudocode.

Proposition~74 asserts that realizing a safe source of the active
skeleton of a reducible graph in the full graph leaves an active
skeleton with a unique safe source. We first give a smallest branching
example, then trace what can happen to characters hidden in the
original skeleton.

\subsection{Conventions for sources and safety}

In a component $W$ the positive species set of a black character is its
support. For a red character with neighborhood $D$ it is $W\setminus D$.
Definitions~24--27 compare positive sets and take maximality among
black characters. The \emph{ordinary skeleton} $G^M$ keeps the maximal
black supports and their incident species. The \emph{active skeleton}
$G^A$ also keeps red characters and their neighbors. We apply the
distinct-species convention of Remark~8 after projection. Equal row
profiles give one poset element and count once in Definition~36.
The original rows remain distinct in the full graph. Only in the
safety projection, \emph{after} selecting the maximal black supports,
do we keep one representative per positive set, preferring black in
a mixed tie under Definition~27. The full state retains every actual
red loss until cleanup.

The \emph{signature} of a projected row in $G^M$ is the set of maximal
black characters it carries. By Definition~19 the Hasse diagram orders
the observed signatures by inclusion. A source is a minimal nonempty
signature in that diagram. In particular the diagram uses the projected
rows, which may have lost black incidences in forming $G^M$.

Definition~13 calls a graph reducible if it is connected, has no
universal character of either color and admits a reduction. For safety
tests we extend this convention to residual graphs. After each gain
we clean up as in Section~\ref{sec:components}, accept an empty result
and test each remaining component separately for a reduction. A
projected skeleton may itself have universals. We form the signatures
before cleanup and allow those universals to be realized or removed
in a reduction. For example, black $12$ and red $23$ form a cleaned
component on $123$ with pair $(123,3)$ for the black character. Its
ordinary projection consists of a single universal on $12$.

Applied directly to $G^A$, Definitions~2, 11 and~20 test a species
by its incident characters of both colors. Its incidence set must be
minimal under inclusion, every order of its black characters must
isolate it, and the result must admit a reduction in each order.
We call such a row a \emph{safe species of $G^A$}. The \emph{active
list} imposes a further filter. It starts with sources of the ordinary
diagram of $G^M$ and keeps a signature if some representative is safe
in $G^A$. A safe species of $G^A$ can project to a sink of the ordinary
diagram, as in Appendix~\ref{sec:empty}.

For the chain test of Definitions~46 and~48, start with the source and
follow a nontrivial saturated path to a sink of the ordinary diagram.
Realize the additional characters on each arc in the active graph.
The source must be realizable and the path must create no red
$\Sigma$-graph, equivalently no crossing red neighborhoods. Indeed
the three nonempty parts of a crossing supply the three row vertices
of the induced five-vertex path.

The competing moves in the next examples have singleton signatures.
In the four-row example and the two examples with nondegenerate
skeletons at both stages, the competing rows have no red incidences
and are also minimal under inclusion of \emph{positive} character sets in $G^A$.

\subsection{A dimension-minimal example}\label{sec:tiny}

Consider the matrix
\[
\begin{array}{c|ccc}
 & A & X & Y\\ \hline
1&1&0&0\\
2&1&1&0\\
3&1&0&1\\
4&0&1&1
\end{array}
\qquad
\begin{aligned}
 S_A&=123,\\
 S_X&=24,\\
 S_Y&=34.
\end{aligned}
\]
All supports are maximal. Row 1 is a source. Gaining $A$ isolates
row 1 and leaves on $234$ the black supports $24,34$ and the red
neighborhood $D_A=4$. This component is connected. Its ordinary
signatures are $X,Y,XY$, where juxtaposition lists the characters
present. Rows 2 and 3 are sources of the nontrivial chains $X<XY$
and $Y<XY$.

Gaining $X$ at row 2 leaves red neighborhoods $3,4$ and makes $Y$
universal on $34$. Removing $Y$ frees each red character in its own
component. Gaining $Y$ at row 3 works by interchanging rows 2 and 3
and characters $X,Y$. These reductions prove safety of the initial
source and of both residual sources, with a red character still active
at the choice. For example the event pairs for $A,X,Y$ can be
\[
                   (1234,4),\qquad (234,3),\qquad(34,\emp).
\]
The two choices have distinct profiles. This contradicts the uniqueness conclusion of Proposition~74 with
the residual convention above. Appendix~\ref{sec:hidden} gives two
continuations even if the next residuals must be nonempty and connected.

\paragraph{Minimality.}
Consider a nonempty cleaned residual component with two distinct next
black source signatures after a realization that isolates a row.
At least one gain has been used and two incomparable nonempty signatures
require at least two remaining black characters. Thus at least three
columns are needed. A connected incidence component with an edge on one
or two rows has a universal character, since connecting two rows
requires an edge containing both. At least three rows must therefore
remain after cleanup, and at least one has disappeared. The example
attains both bounds with no initial universal. A terminal result is
possible even on three rows without an initial universal. With black
supports $12,23$, gaining $12$ at row 1 leaves red $3$ and makes $23$
universal. Cleanup clears the graph, so there is no further choice.

\subsection{Hidden columns and nondegenerate skeletons}\label{sec:hidden}

On four rows take $A=123$, $T=234$, $X=24$, $Y=34$. The last two
supports lie strictly under $T$. Realizing $A$ at row 1 makes $T$
universal on $234$. Its removal exposes exactly the active graph of
Appendix~\ref{sec:tiny}, with all positive character sets distinct.

A non-maximal example with three columns on five rows is
$X=12$, $Y=134$, $A=1235$. Realize $A$ at row 5. The residual has
red neighborhood $4$. Rows 2 and 3 witness the safe singleton signatures
$X,Y$ under Definition~2 and the ordinary diagram. Gaining $X$ leaves
loss $34$ and makes $Y$ universal on $134$. Gaining $Y$ instead leaves
loss $2$, and $X$ clears on $12$ while the red $4$ clears separately.
As a convention check only, take $A=1234$, $X=23$, $Y=34$ on four rows.
Realizing $A$ explicitly leaves no red vertex and two choices. The
initial universal puts this $4\times3$ variant outside the hypothesis
of Proposition~74.

For comparison the finite check in Appendix~\ref{sec:checks} exhausts
connected feasible $4\times3$ inputs with distinct rows, distinct
nonconstant columns and at least one non-maximal column. It keeps
moves isolating an actual projected source representative in the full
graph, with a nonempty reducible residual and no equality of positive
sets between a red and a maximal black character. Every such outcome
has one next signature on the filtered active list.

\paragraph{A nondegenerate example at both stages.}
We evaluate Definition~36 on distinct projected row profiles. A skeleton
on black character set $I$ is degenerate when these are exactly the signatures
$I\setminus\{i\}$ for $i\in I$, possibly also $I$. Consider
\[
\begin{array}{c|cccc}
 & A&X&Y&Z\\ \hline
1&1&1&0&0\\
2&0&1&1&0\\
3&1&0&1&1\\
4&1&0&0&1\\
5&1&0&0&0
\end{array}
\qquad
\begin{aligned}
 A&=1345,& X&=12,\\
 Y&=23,& Z&=34.
\end{aligned}
\]
Initially $A,X,Y$ are maximal and $Z\subsetneq A$ is hidden.
Row 5 carries only $A$. Realizing it removes row 5 and leaves the
connected component on $1234$ with black supports $12,23,34$ and
red neighborhood $2$. The ordinary signatures in row order are
$X,XY,YZ,Z$. Both endpoints are safe, as the following reductions show.
\begin{enumerate}
\item Gain $X$ on $1234$, requiring $34$. Gain $Y$ on $234$,
requiring $4$. Now $Z$ is universal on $34$ and the red sets clear.
\item Gain $Z$ on $1234$, requiring $12$. Gain $Y$ on $123$,
requiring $1$. Now $X$ is universal on $12$ and the red sets clear.
\end{enumerate}
The original red $2$ is compatible throughout both reductions. Deleting
$Z$ from a witness with first gain $A$ preserves that start by
restriction, so row 5 is safe both on the initial skeleton and in the
full graph. Each ordinary skeleton has three maximal characters and a
singleton pattern, excluding degeneracy. The two residual chains
$X<XY$ and $Z<YZ$ are active under Definition~48. The old diagram
could not record the second endpoint, which appears when $Z$ becomes
maximal.

\paragraph{Two nonempty continuations.}
On six rows take
\[
                (A,X,Y,Z)=(12456,123,234,345).
\]
All four supports are maximal and the six projected rows are distinct.
Gaining $A$ at row 6 leaves red $3$ and ordinary profiles
$X,XY,XYZ,YZ,Z$ in row order. Both the initial and residual ordinary
skeletons are nondegenerate. Row 1 starts the active chain $X<XY<XYZ$,
and row 5 starts $Z<YZ<XYZ$.

Gaining $X$ at row 1 leaves the component on $2345$ with black
$234,345$ and red $3,45$. Gaining $Z$ at row 5 instead leaves the
component on $1234$ with black $123,234$ and red $3,12$. Each component
is connected, nonempty and free of universals. Gaining $Y$ requires
loss $5$ in the first case and $1$ in the second. Cleanup then finishes
both reductions. The loss tuples in the original column order are
\[
                (3,45,5,\emp) \qquad\text{and}\qquad (3,\emp,1,12).
\]
Thus the initial source is safe, and each competing move leaves a
reducible graph even in the strict sense of Definition~13.

\paragraph{Two independent components.}
On seven rows take the six black supports
\[
              1234,\quad 234567,\quad 23,\quad 34,\quad 56,\quad 67 .
\]
The graph is connected. Realizing the first column at row 1 makes the
second universal and creates red neighborhood $567$. After the second
column clears, this red edge is universal in its own component and
also clears. The all-black components on $234$ and $567$ each consist
of two overlapping pairs. Either endpoint gain reduces its component,
so each has two safe sources. This also proves safety of the initial
move and shows how cleanup can remove every active character.

\section{Which source lists suffice?}\label{sec:search}

Lines 6--7 of Algorithm~2 request safe species of $G^M$. The outline
and proof of Theorem~75 discuss safe species of $G^A$. Applying
Definitions~2, 11 and~20 directly to $G^A$ does not require a source
of the ordinary diagram. We therefore distinguish the filtered active
list below from the broader test suggested by that prose.

Line 14 assigns the status of a recursive call to the current status.
The pseudocode leaves rollback, early success and the success return
for a nonempty call implicit. The proof describes a retry from the
original graph. We analyze the following explicit rules for those trials.

\begin{enumerate}
\item Work on one cleaned component at a time. The \emph{ordinary list}
consists of safe source signatures of $G^M$. The \emph{active list}
starts with all sources of the same ordinary diagram and tests their
representatives for safety in $G^A$, as in Appendix~\ref{sec:uniqueness}.
\item For a candidate, realize its \emph{projected black characters}
in the full graph, skipping characters already cleared. Clean up after
each gain. Accept this trial if every remaining component succeeds.
On failure restore the input of the call and try the next candidate.
The empty graph succeeds. A red crossing or an exhausted list fails.
Recursive results are not memoized.
\item Test separately the instruction in the \S8 outline to realize all
maximal characters of a degenerate ordinary skeleton in arbitrary order.
We apply Definition~36 to distinct projected profiles. This batch,
called the \emph{shortcut}, replaces the candidate list at that call.
\end{enumerate}

Theorem~66 concerns computing safe species in an active skeleton with
nondegenerate ordinary skeleton. To separate list computation from
the effect of using a list, the finite tests compute safety directly.
They try all orders of a projected signature and check actual residual
reducibility on the selected projection. A separate variant implements
the nontrivial saturated-chain test of Definition~48. The branching
bounds in Appendix~\ref{sec:layers} allow unit cost for obtaining a list.

\subsection{An empty active list despite a safe species}\label{sec:empty}

Take the three arms $12,13,14$ on four rows and add the hidden singleton
$1$. All three outer rows are safe initially. For instance, gain $12$.
The active skeleton on $134$ now has black supports $13,14$ and red
neighborhood $34$. The positive set of this red character is $1$.
The hidden black singleton has already been removed by maximality,
so it cannot displace the red character in the projection.
The ordinary sources are rows 3 and 4. Realizing
$13$ adds red $4$, but black $14$ and red $34$ still connect all three
rows. Row 3 has not been isolated. Row 4 fails symmetrically.

Write $R$ for the red character with neighborhood $34$. The incidence
sets in $G^A$ at rows 1, 3 and 4 are respectively
\[
               \{13,14\},\qquad \{13,R\},\qquad \{14,R\}.
\]
All three are minimal. In particular row 1 is incidence-minimal even
though its ordinary signature is the sink. Gaining $14$ after $13$
adds loss $3$ and frees first $34$ and then the singletons. The reverse
order also clears $G^A$. Thus row 1 is a safe species under
Definitions~2, 11 and~20. In the full graph the hidden singleton can
then be realized on its own.

The ordinary-source filter excludes row 1, so the active list is empty.
Symmetry gives the same outcome after every initial choice. Without
the shortcut the filtered active list rejects this feasible input.
The ordinary list and the shortcut both succeed here.

\subsection{Degenerate skeletons for which every batch order fails}\label{sec:shortcut}

The following matrix and event pairs give an explicit feasible input.
The column order is $P,Q,L,X,T$.
\[
\begin{array}{c|ccccc}
 &P&Q&L&X&T\\ \hline
1&1&1&0&0&1\\
2&1&0&0&0&1\\
3&0&0&1&0&1\\
4&0&1&1&1&1\\
5&0&0&0&1&0
\end{array}
\qquad\qquad
\begin{array}{c|ccc}
 i&S_i&A_i&B_i\\ \hline
 P&12&12345&345\\
 Q&14&1345&35\\
 L&34&345&5\\
 X&45&345&3\\
 T&1234&12345&5
\end{array}
\]
For a direct tree certificate take the path from the zero root with
successive events
\[
              P^+,\quad T^+,\quad Q^+,\quad P^-,\quad
              L^+,\quad X^+,\quad Q^- .
\]
Place row 2 after $T^+$, row 1 after $Q^+$ and row 4 after $X^+$.
From the endpoint branch to row 3 by $X^-$ and to row 5 by
$L^-,T^-$. Every signed event is used at most once.

Only $X,T$ are maximal. The five projected rows are $T,T,T,XT,X$.
The three copies of the $T$-only profile count once under our convention,
giving the degenerate two-character
skeleton $X,T,XT$ of Definition~36.
Gaining $X$ first forces loss $123$ and makes $T$ universal on $1234$.
Gaining $T$ first produces loss $5$. The remaining supports still
connect all five rows, so an immediate gain of $X$ again forces $123$,
and row 5 clears. Both orders leave black supports $12,14,34$ and the
required set $123$ on $1234$. By~\eqref{eq:force}, $14$ forces loss
$23$ and $34$ forces loss $12$. These losses cross.

Thus the shortcut discards every solution. The ordinary list without
the shortcut can gain $T$, expose $P$ and gain $P$ before $X$, as in
the certificate with the first two gains interchanged. Row 5, carrying
only $X$, also illustrates the distinction between safety in the
skeleton and safety in the full graph. Its gain reduces the skeleton
and even isolates the row in the full graph, yet the full residual
is infeasible.

\paragraph{Three maximal characters.}
The degenerate case of Theorem~72 mentions at least three characters.
Definition~36 and the \S8 shortcut give no such cutoff. The following
six-row instance meets this threshold. Its losses are in column order.
\[
 \begin{aligned}
 (S_1,\ldots,S_6)&=(12,14,34,456,12346,12345),\\
 (B_1,\ldots,B_6)&=(3456,356,56,3,5,6).
 \end{aligned}
\]
The gains $S_i\cup B_i$ and losses are laminar. The last three supports
are precisely the maximal ones. Calling them $C,D,E$ in order, we
obtain the three co-singleton profiles $DE,CE,CD$ and the full profile
$CDE$ after identifying equal rows. Until $C$ is gained it connects
rows 5 and 6 to the path $12,14,34$ through row 4. Its loss must
therefore be $123$. The other two maximal characters can lose only
row 5 and row 6, respectively, and any such singleton losses clear
once the batch ends. All six permutations leave black $12,14,34$
and red $123$, the same infeasible component as above.

The identification of projected rows matters in both examples.
On a connected all-black input every row belongs to some maximal
support. If the raw projected rows themselves satisfy Definition~36,
each maximal support omits exactly one row, the unique species with
the corresponding co-singleton profile. Each gain in the batch can
then require at most a singleton loss.

\subsection{Completeness of ordinary lists with full retries}\label{sec:ordinary}

Proposition~28 supplies a maximal character that can start a reduction
of both the full graph and its ordinary skeleton. A candidate in the
ordinary list can require several gains. The following argument locates
an entire signature among the gains spanning the component.

\begin{lemma}\label{lem:ordinary}
In a feasible connected component $W$ after cleanup, with at least one
pending character, some safe source of the ordinary skeleton has a
projected signature whose realization preserves feasibility of the
full component. Here safety allows universals in the projection to be
cleared by reduction, accepts an empty residual and tests each remaining
component separately after cleanup.
\end{lemma}

\begin{proof}
Fix a local solution. Lemma~\ref{lem:components} gives a black support
$S$ with gain $W$. If $S\subsetneq T$ for another black support $T$,
the gain of $T$ meets the loss $W\setminus S$ and contains $S$.
Laminarity forces it to contain that loss as well, so it too equals
$W$. We may therefore choose $S$ maximal.

Put $D=W\setminus S$, a nonempty proper clade since universals have
cleared. Every other distinct maximal support meets $D$. Consider
the gains of maximal characters whose gains are proper subsets of $W$.
Each such gain lies in $D$ or contains $D$. The gains containing $D$,
together with $D$ itself, form a chain with a largest member
$K\subsetneq W$. Thus $K$ contains every proper gain of a maximal
character.

A row outside $K$ belongs to $S$. All maximal characters it carries have
gain $W$. Its ordinary signature contains a minimal nonempty observed
signature $q$, so every character of $q$ also has gain $W$.

Realize $q$ in any order. At each move replace the realized pair by its
loss requirement, retain the other pairs and restrict them to the
new components. Every pending member of $q$ still has gain equal to
its entire current component. Automatic deletions only remove constraints.
This preserves feasibility throughout. The argument applies also after
first restricting to the ordinary skeleton's columns and components.
There a row of signature $q$ loses every black incidence and receives
no red incidence, since it carries each character being gained. It is
isolated in every order, proving safety in that skeleton.
\end{proof}

Induction on the remaining events now gives completeness of the
ordinary-list recursion with exact lists, full retries, conjunction
over components and no shortcut. Corollary~\ref{cor:reduce} gives
soundness. A representative of $q$ may retain hidden black neighbors
in the full graph. The guarantee concerns the projected gains, and
Appendix~\ref{sec:shortcut} shows why retries can be necessary.

\section{Repeated branching in the recursive search}\label{sec:layers}

Two safe choices at one step do not determine a search-tree bound.
We construct a layer in which both trials require a fresh visit to
the same smaller infeasible component. We then place the resulting
search inside a realizable input, as required by the reducibility
hypothesis of Theorem~75.

\subsection{A layer with two visits to the previous instance}\label{sec:layer}

Let $H$ be a connected all-black instance on $V$ without a universal
character. In the second application include one nonempty proper red
neighborhood $D\subsetneq V$ in this component. The black graph
on $V$ remains connected.
Adjoin four rows $a,b,c,d$, extend the old black columns by zeros,
and retain $D$ if present. Write $E=V\cup\{a\}$. The three new black
supports of $L(H)$ are
\[
               X=E\cup\{b\},\qquad Y=\{b,c\},\qquad Z=\{c,d\}.
\]
They are precisely the maximal black supports. The projected signatures
on $E,b,c,d$ are $X,XY,YZ,Z$, respectively. The ordinary skeleton is
nondegenerate. Rows $a,d$ carry only $X,Z$, respectively, even in the
full graph. Any old red neighborhood lies inside the $X$-only class
and misses $a$. Thus the two rows are incidence-minimal. The following
traces establish safety on the projections and describe what each
trial does to the full graph.

\paragraph{Gaining \texorpdfstring{$X$}{X} first.}
Its loss is $\{c,d\}$. Row $a$ disappears and $H$ separates immediately,
with $D$ if present. On $b,c,d$ the black supports are $Y,Z$ and the
red neighborhood is $\{c,d\}$. The source $Y$ at $b$ has loss
$\{d\}$, after which $Z$ clears and the red sets clear. In the
skeleton alone, $D$ became free as soon as $X$ was gained.

\paragraph{Gaining \texorpdfstring{$Z$}{Z} first.}
Its loss is $E\cup\{b\}$ and row $d$ disappears. The next maximal
supports are $X,Y$. The source $Y$ at $c$ is safe in the active
skeleton. Gaining it has loss $E$. Both $X$ and the loss of $Z$
are now universal on $E\cup\{b\}$. Clearing them makes $E$ universal
in its own remaining component. This exposes exactly $H$ on $V$,
with $D$ if present. If the shortcut gains $X$ before $Y$ at this
intermediate two-character skeleton, $X$ adds only the loss $\{c\}$.
The red neighborhood $E\cup\{b\}$ maintains the connection through
$b$ until $Y$ is gained. The same $H$ is exposed.

Restricting the traces to the skeleton verifies the two active chains
$X<XY$ and $Z<YZ$. Every new red set contains or misses $D$, and
the red sets created along each trace are compatible. A red-crossing
test therefore permits both trials. If $H$ is infeasible, so is $L(H)$
by restriction. The $X$ trial has a solvable companion component, and
the $Z$ trial must try the safe $Y$ continuation before it can report
failure, unless the shortcut already exposes $H$. Thus the search
visits $H$ at least twice with either source list and either convention
at the intermediate degenerate skeleton.

\subsection{An infeasible family and an exact call count}\label{sec:count}

Take $H_0$ on four rows with black supports $12,13,24,34$, the cycle
of~\cite[Example~2 of the preprint]{paired} up to relabeling. By symmetry
try $12$ as the full gain guaranteed in a solution by
Lemma~\ref{lem:components}. Its loss $34$ forces gains $134$ and $234$
for $13$ and $24$, respectively. They cross. Hence $H_0$ is infeasible.
The instance $L^k(H_0)$ has $4+4k$ rows and $4+3k$ columns. Iterating
the two trials gives at least $2^k$ visits to $H_0$.

For the active list without the shortcut, number the rows in the order
of construction and visit components in increasing order of their
row masks, stopping at the first failure. Let $C_k$ count calls,
including the current one. The base has one call since its entire
black graph is its skeleton and no candidate has a reducible residual.
After $X$ the smaller failed instance precedes the companion on $b,c,d$.
After $Z$ there is one two-column skeleton call and then the smaller
failed instance. Only $Y$ is on that intermediate active list. Gaining
$X$ would leave its source attached to the red $E\cup\{b\}$. Hence
\[
             C_0=1,\qquad C_k=2C_{k-1}+2,\qquad C_k=3\cdot 2^k-2.
\]
The count concerns calls of the recursion, even if its safety tests
are supplied for free.

\subsection{Exponential work on realizable inputs}\label{sec:yes}

Write $[t]=\{1,\ldots,t\}$. Start on $V_0=[4]$ with the three black
supports $12,14,34$. Append $k$ layers, numbering each new group in
the order $a,b,c,d$, to obtain a black instance $J_k$ on $V_k=[4+4k]$.
Imposing $D=123$ on $J_k$ makes it infeasible by restriction to the
crossing losses in Appendix~\ref{sec:shortcut}. This is the red case
of Appendix~\ref{sec:layer}. Its active search has the same recurrence
as $C_k$ since at the base all three supports are maximal, the red
character survives projection, and no source can leave a feasible
residual.

Now adjoin one row $N=5+4k$ and two black supports
\[
                X_*=[N]\setminus\{1,2,3\},\qquad T=[N-1] .
\]
Call this all-black instance $K_k$. It has $5+4k$ rows and $5+3k$
columns. All old supports lie in $T$. Rows 1, 2 and 3 all project to
$T$ alone. Counting this profile once gives the three signatures
$T,X_*T,X_*$ and hence the degenerate skeleton of
Appendix~\ref{sec:shortcut}. For $k=0$ we recover its five-row matrix.

\paragraph{A uniform certificate.}
Let $I_j=\{j,j+1,\ldots,N\}$. The middle three lines of the table
apply for every layer appended to $t$ rows, where
$t=4,8,\ldots,4k$.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Support & Gain & Loss\\
\midrule
$12$ & $[N]$ & $I_3$\\
$14$ & $\{1\}\cup I_3$ & $\{3\}\cup I_5$\\
$34$ & $I_3$ & $I_5$\\
\midrule
$[t+2]$ & $[N]$ & $I_{t+3}$\\
$\{t+2,t+3\}$ & $I_{t+2}$ & $I_{t+4}$\\
$\{t+3,t+4\}$ & $I_{t+3}$ & $I_{t+5}$\\
\midrule
$X_*$ & $I_3$ & $\{3\}$\\
$T$ & $[N]$ & $\{N\}$\\
\bottomrule
\end{tabular}
\end{center}
Subtracting each loss gives the indicated support. All tails strictly
inside $I_3$ used here start at 5 or later. They lie in $\{3\}\cup I_5$
and miss $\{3\}$. The larger sets form the chain
\[
      \{3\}\cup I_5\ \subsetneq\ I_3\ \subsetneq\
      \{1\}\cup I_3\ \subsetneq\ [N].
\]
This proves laminarity. In particular $K_k$ is connected, has no
universal character and is reducible by Corollary~\ref{cor:reduce},
so it satisfies the hypothesis of Theorem~75.

\paragraph{The unsuccessful first trial.}
The bare row $N$ witnesses the safe skeleton source $X_*$. Trying it
first is an allowed ordering. Its loss is $D=123$, and $T$ clears,
leaving $J_k$ with that red neighborhood. The recursion must spend
at least $2^k$ base visits before it can try the other source. For
the active list with the component order above, the failed subcall
alone takes $3\cdot2^k-2$ calls. The ordinary list with full retries
eventually succeeds by Lemma~\ref{lem:ordinary}.

With the shortcut, even $T$ first followed immediately by $X_*$
forces the same $D$. After $T$ the old instance and $X_*$ still
connect all $N$ rows, and the loss $\{N\}$ clears when $X_*$ is
gained. Both batch orders therefore lead to the same exponential
search and rejection of a realizable input.

The number of visits is exponential in the number of characters with
linearly many rows. The argument counts recursive trials in the
exploration tree for the two lists and retry rules of
Appendix~\ref{sec:search}. Memoizing
identical subinstances could merge the repeated visits in this family.
Bounding the number of distinct states would require a separate
argument. The component algorithm of Section~\ref{sec:algorithm} avoids the
repeated visits by testing each proposed loss before committing to it.

\section{Boolean projections of completions}\label{sec:boolean}

Can one describe the possible losses or relative positions of gains
by a 2-CNF formula? For crossing supports $S_i,S_j$ the gains meet,
so at least one of $A_i\subseteq A_j$ and $A_j\subseteq A_i$ holds.
Both can hold. For example, if the complements are disjoint, both
gains can equal $U$ and the complements can be their losses. Encoding
the two weak inclusions as exclusive alternatives would lose this case.

For a statement $P$ let $[P]$ denote its indicator. We give three exact
projections, each taken over all laminar completions of the indicated
columns. In the bit strings below the coordinates are read from left to
right.

\paragraph{Loss bits on three arms.}
For $12,13,14$ on four rows, the possible loss triples are exactly
\[
                    (34,4,3),\quad (4,24,2),\quad (3,2,23).
\]
Some gain covers the component by Lemma~\ref{lem:components}. If it
is the gain of $12$, its loss $34$ crosses both other supports and
forces the remaining pairs by~\eqref{eq:force}. Symmetry gives the
other two triples, and all three are laminar completions. Consequently
\[
       \bigl([3\in B_1],[4\in B_2],[2\in B_3]\bigr)
                \quad\text{ranges over}\quad \{110,011,101\}.
\]
Complementing the three bits gives the exact-one relation. Four rows
are minimal for such a signed exact-one test using one loss bit on
each of three pairwise crossing supports. On three rows those supports
must be the three pairs. The only possible loss bit for each pair is
its missing row. At most one gain can remain a proper pair, and each
choice of that pair as well as three full gains is feasible. This gives
four patterns. Fewer than three rows cannot witness a crossing.

\paragraph{Gain inclusions.}
On $12,13,123,14$ consider the bits
\[
          [A_1\subseteq A_2],\qquad
          [A_2\subseteq A_4],\qquad
          [A_3\subseteq A_4].
\]
Restrict to columns $1,2,4$. The preceding triples give gain triples
$(U,134,134)$, $(124,U,124)$ and $(123,123,U)$, respectively.
The additional gain $A_3$ is $123$ or $U$. In the first two cases
$123$ crosses a gain, so $A_3=U$ is forced. In the third case
$A_4=U$. All three extend by taking $A_3=U$ and $B_3=4$.
The exact projection is therefore $\{100,010,111\}$.

\paragraph{Three negated literals.}
For $12,13,1234,45$ on five rows the bits
$([3\in B_1],[4\in B_2],[2\in B_4])$ realize
$\{0,1\}^3\setminus\{111\}$. Here are witnesses for all seven patterns.
\begin{center}
\begin{tabular}{@{}ccccc@{}}
\toprule
Bits & $B_1$ & $B_2$ & $B_3$ & $B_4$\\
\midrule
$000$ & $\emp$ & $2$ & $5$ & $\emp$\\
$001$ & $\emp$ & $2$ & $\emp$ & $123$\\
$010$ & $45$ & $245$ & $5$ & $\emp$\\
$011$ & $45$ & $245$ & $5$ & $2$\\
$100$ & $3$ & $\emp$ & $5$ & $\emp$\\
$101$ & $3$ & $\emp$ & $\emp$ & $123$\\
$110$ & $345$ & $45$ & $5$ & $\emp$\\
\bottomrule
\end{tabular}
\end{center}
To exclude $111$, suppose that $3\in B_1$, $4\in B_2$ and
$2\in B_4$. We have $2\in B_4\subseteq 123$ and $134\subseteq A_2$.
If $B_4$ misses $A_2$, then $B_4=2$. Otherwise $B_4\subseteq A_2$
since $4\notin B_4$. Now $2\in B_2$, so $B_4$ meets $B_2$ and
must lie inside it since $4\in B_2\setminus B_4$. Again $B_4=2$,
as $B_2$ excludes 1 and 3. Thus $A_4=245$. Both $A_1$ and $A_2$
meet $A_4$ and contain row 1, forcing both to contain $A_4$. This
gives the crossing losses $B_1=345$ and $B_2=245$, a contradiction.

\paragraph{The majority obstruction.}
Every relation defined by a 2-CNF formula is closed under coordinatewise
majority. If the majority of three models falsified a binary clause,
each of its literals would be false in at least two models. Some model
would falsify both. The same reasoning covers unit clauses. For
existential auxiliary variables choose full witnesses for the three
tuples and take their majority before projecting. Closure thus survives
existential quantification. The first two relations above have
majorities $111$ and $110$, respectively, outside the relation. In
the third, $110,101,011$ have majority $111$. Consequently none of
these exact projections has a direct 2-CNF representation, even with
existential auxiliary bits.

\paragraph{Local consistency.}
A truth table for one collection of columns does not determine which
assignments extend across several collections. The four arms
$12,13,14,15$ give a failure of the three-wise Helly property. Each
triple is the feasible three-arm example with one unused row. All four
are infeasible. A full gain for $12$ forces clade $345$, which in turn
forces crossing losses $45,35$ for $13,14$. Symmetry excludes every
possible full gain. Theorem~\ref{thm:extension} tests extendibility of
a prescribed hierarchy without encoding the entire completion space.

\section{Finite checks}\label{sec:checks}

\paragraph{Hereditary constraints.}
Our program \texttt{verify\_hereditary.py} implements
Section~\ref{sec:oracle}, including class compression and the doubling
schedule. An independent test builds rooted binary trees by adjoining
each new leaf as a sibling of each possible clade, including the root. For each tree it indexes all differences
of nested clades with their loss sets, allowing empty events.
Intersecting the indices of the allowed pairs across columns and
requiring every prescribed clade tests for a common tree. Internal
and repeated placements can be moved to distinct leaves on unchanged
edges, and multifurcations refined without changing any event.
Conversely the selected pairs in any one tree are laminar.

On four labeled rows there are six pair supports with five nonempty
hereditary families each, and four triples with two each. Take all
multisets of three of these 38 types, and prescribe either nothing
or one of the ten nontrivial proper clades. Among
$11\binom{40}{3}=108{,}680$ cases, $25{,}256$ are feasible. The program
also samples 500 cases at each of five, six and seven rows, including
up to three prescriptions. It checks~\eqref{eq:extension}, the decision,
and the legality of every returned loss vector. A reverse traversal
of the tree reconstructs the descendant sets of all loss edges from
the placements and compares them with the reported and fixed losses.
It tests the lower-bound family with one, two, seven and 31 copies,
including every single denial. The tests do not measure RAM costs.

\paragraph{Interval prefixes.}
The program \texttt{verify\_intervals.py} compares the halving step of
Section~\ref{sec:intervals} with explicit unions. It checks all
667,655 ordered lists of one to three labels on $4\le d\le7$ positions,
each label having at most two runs and size between $2$ and $d-2$.
Repeated labels and lists never reaching $d-1$ are included.

\paragraph{Shared budgets.}
The program \texttt{verify\_budgets.py} checks the unit-budget formula
against direct completion in 45,760 four-row cases. It also checks
the repeated arms through four copies and the auxiliary block for
$2\le b\le8$. The tests use enumeration in place of closure.

\paragraph{Fixed relations.}
The independent enumerator in \texttt{verify\_rules.py} tries subsets
of zero rows directly. For $2\le a\le6$ it compares the local loss
triples with the vertex table and tests the edge relation for
$1\le b\le5$. Other tests check the copy replacement, the literal
clauses, and filling one or two extra unit coordinates while allowing
events to extend beyond their own blocks. These finite checks do
not establish the classification.

\clearpage
\paragraph{Ordinary recognition.}
The separate \texttt{verify\_1dollo\_polytime.py} compares the component
algorithm with tree enumeration, paired-column completion and two
red-black reduction conventions. Its topology test tracks the remaining
global gain and loss budgets through both subtrees. On acceptance it
checks the loss masks, then independently replays all signed events,
parent references and row placements. The full suite includes all
$2^{10}$ families of distinct pair and triple supports on four rows.
Constants, duplicates and singletons do not change ordinary feasibility.
Adding zero, one or two nontrivial proper prescribed clades gives
$57{,}344$ cases, of which $8{,}864$ are feasible. Three such distinct
clades would already exceed the laminar bound with the four singletons
and the root. The supplement gives the sampling seeds.

\paragraph{Source lists and repeated calls.}
The restricted $4\times3$ test of Appendix~\ref{sec:hidden} checks
84 eligible families and 24 retained moves. On 5,000 sampled connected
non-maximal inputs the ordinary list without the shortcut missed no
feasible instances. The filtered active list missed 1,405 without
the shortcut and 642 with it. The chain test with the shortcut missed
1,082. The tests implement Appendix~\ref{sec:search}, with equal
projected profiles identified, black preferred in mixed ties, and
increasing support masks within arcs and shortcut batches.
The chain variant tries every ordering of the source signature and
requires a qualifying path for each, using the active list on a
degenerate skeleton if the shortcut is disabled. These
counts concern that sample and those conventions only.

The program checks the explicit examples, both batch orders on five
rows and all six on six rows, the projections in
Appendix~\ref{sec:boolean} and the exact active-list recurrence on
$L^k(H_0)$ through $k=8$. On $K_k$ it checks the displayed certificates,
both bad prefixes and at least $2^k$ total calls through $k=8$ for
the filtered active variants and the chain variant with the shortcut,
and through $k=4$ for the ordinary variants. It counts recursive calls,
not visits to a particular base instance.

\clearpage
\section{Formal statements and their scope}\label{sec:lean}

The Lean~4 development distinguishes decision, reconstruction and
cost. A tree has a parent map with decreasing depth, one signed bit
flip per non-root vertex and a placement for every row. Loss sets
are read from descendants of actual loss edges. The unrestricted
predicate on distinct supports and the hereditary predicate on
indexed columns are separate.

\paragraph{Extension and recognition.}
Lean verifies Lemmas~\ref{lem:pairs} and~\ref{lem:force},
Theorem~\ref{thm:extension} including both containments for every old
witness, and the pairwise extension criterion. It also proves the
component rules and the red-black equivalence
(Lemma~\ref{lem:components} and Corollary~\ref{cor:reduce}).
For Theorem~\ref{thm:main} the dense execution assumes positive
dimensions and downward closure including acceptance of the empty
loss. It proves equivalence of acceptance and tree existence, validity
of each returned tree with at most $2m$ edges, and a legal log of
at most $400m$ queries. A separate decision tree for reconstruction
uses at most $3m$ queries. The lower bound uses one anchor and $m-1$
other columns at total width $m$.

\paragraph{Cost and row order.}
The formal execution advances trials in round-robin order.
Section~\ref{sec:cost} restarts them with doubling budgets. Lean bounds
the dense execution by $6{,}600{,}000\,nm\min\{n,m\}$ units of block
work. With a valid supplied order the bound is $6{,}600{,}007\,nm$,
including its check. Both reserve at most $4{,}096\,nm$ words.
These are bounds on specified charges and reservations. The argument
for word arrays, including the lookup of a missing child, is analytic.
For Theorem~\ref{thm:linear}, the formal implication from unrestricted
reconstruction gives sound rejection or existence of one suitable
permutation for all hereditary rules. Its linear bound starts with
the supplied permutation. Extraction from the returned tree and its
cost are proved in Section~\ref{sec:intervals}. The deterministic
cell-probe lower bound is formalized for unrestricted inputs. The
same bound with a promised valid order follows on paper.

\paragraph{Shared losses.}
Theorem~\ref{thm:rules} for general fixed relations, including the
construction for odd thresholds and the filling of omitted coordinates,
is proved on paper. For both Corollary~\ref{thm:joint} and the joint
oracle, Lean uses laminar event certificates. Section~\ref{sec:rules}
relates them to actual loss edges. The formal results for pair
budgets include a charged algorithm for $b\le1$,
a polynomial certificate verifier and both directions of the quadratic
reduction for each $b\ge2$, with the stated matching and multiplicity
properties. The source graph has degree at most four. Its classical
hardness is external~\cite{gjs}. Lean also verifies the projections in
Appendix~\ref{sec:boolean} and the $3^k$ joint-query bound. Its negative
oracle excludes the upward closure of the attainable minima, whereas
Section~\ref{sec:jointoracle} uses a strict bound on their total size.
Both arguments add one minimal vector at a time.

\paragraph{Recursive searches.}
The formal results include Lemma~\ref{lem:ordinary}, completeness
with full ordinary retries, and the small counterexamples in
Appendices~\ref{sec:uniqueness} and~\ref{sec:search}. In the expanded
search model the active call count is $3\cdot2^k-2$ on $L^k(H_0)$ and
the ordinary failed trial on feasible $K_k$ costs at least $2^k$ calls.
The active count on the failed subproblem of $K_k$ also has a proof
in a separate packed model. These are call counts. The named base
visits, dimension minimality and the range of shortcut conventions
are justified in the text. Equivalence of the expanded semantics with
the flat bit-mask evaluator at arbitrary depth has not been formalized.


\begin{thebibliography}{99}
\raggedright

\bibitem{goldberg}
L.~A. Goldberg, P.~W. Goldberg, C.~A. Phillips, E.~Sweedyk, and T.~Warnow.
\emph{Minimizing phylogenetic number to find good evolutionary trees}.
Discrete Applied Mathematics \textbf{71}(1--3) (1996), 111--136.
\href{https://doi.org/10.1016/S0166-218X(96)00060-1}{doi:10.1016/S0166-218X(96)00060-1}.

\bibitem{cladistic}
J.~Ma\v{n}uch, M.~Patterson, and A.~Gupta.
\emph{Towards a Characterisation of the Generalised Cladistic Character
Compatibility Problem for Non-branching Character Trees}.
In \emph{Bioinformatics Research and Applications (ISBRA 2011)},
Lecture Notes in Computer Science \textbf{6674}, Springer (2011), 440--451.
\href{https://doi.org/10.1007/978-3-642-21260-4_41}{doi:10.1007/978-3-642-21260-4\_41}.

\bibitem{paired}
P.~Bonizzoni, C.~Braghin, R.~Dondi, and G.~Trucco.
\emph{The binary perfect phylogeny with persistent characters}.
Theoretical Computer Science \textbf{454} (2012), 51--63.
\href{https://doi.org/10.1016/j.tcs.2012.05.035}{doi:10.1016/j.tcs.2012.05.035}.
\href{https://arxiv.org/abs/1110.6739}{arXiv:1110.6739}.

\bibitem{constrained}
P.~Bonizzoni, A.~P.~Carrieri, G.~Della Vedova, and G.~Trucco.
\emph{Explaining evolution via constrained persistent perfect phylogeny}.
BMC Genomics \textbf{15}(Suppl~6) (2014), Article~S10.
\href{https://doi.org/10.1186/1471-2164-15-S6-S10}{doi:10.1186/1471-2164-15-S6-S10}.
Related preprint, \emph{Algorithms for the Constrained Perfect Phylogeny
with Persistent Characters}, \href{https://arxiv.org/abs/1405.7497}{arXiv:1405.7497}.

\bibitem{gusfield}
D.~Gusfield.
\emph{Persistent Phylogeny: A Galled-Tree and Integer Linear Programming Approach}.
In \emph{ACM-BCB} (2015), 443--451.
\href{https://doi.org/10.1145/2808719.2808765}{doi:10.1145/2808719.2808765}.
\href{https://arxiv.org/abs/1506.00678}{arXiv:1506.00678}.

\bibitem{general}
P.~Bonizzoni, G.~Della Vedova, M.~Soto Gomez, and G.~Trucco.
\emph{On Computing the Dollo-1 phylogeny in polynomial time}.
\href{https://arxiv.org/abs/1611.01017v2}{arXiv:1611.01017v2},
submitted November 3, 2016, revised June 16, 2025.

\bibitem{maximal}
P.~Bonizzoni, G.~Della Vedova, M.~Soto Gomez, and G.~Trucco.
\emph{On recognizing graphs representing persistent perfect phylogenies}.
Natural Computing \textbf{24}(3) (2025), 781--795.
\href{https://doi.org/10.1007/s11047-025-10039-4}{doi:10.1007/s11047-025-10039-4}.
\href{https://arxiv.org/abs/2507.18281v1}{arXiv:2507.18281v1}.

\bibitem{dolphyin}
D.~W. Feng and M.~El-Kebir.
\emph{Dolphyin: a combinatorial algorithm for identifying 1-Dollo phylogenies in cancer}.
Algorithms for Molecular Biology \textbf{21}(1) (2026), Article~11.
\href{https://doi.org/10.1186/s13015-026-00303-2}{doi:10.1186/s13015-026-00303-2}.

\bibitem{vule}
T.-A. Vu-Le.
\emph{Constrained persistent perfect phylogeny with few loss choices}.
\href{https://github.com/vltanh/phylogenetics-open-questions/tree/main/answers/packages/bonizzoni2014.1-constrained-completion}{Formal Phylogenetics project}, 3 December 2026.

\bibitem{companion}
Q.~Peng and P.~Wu.
\emph{Linear-Time Unrooted Binary $(1,2)$-Phylogeny and a Trichotomy
for Constrained Persistent Phylogeny}.
Zenodo (2026).
\href{https://doi.org/10.5281/zenodo.25128855}{doi:10.5281/zenodo.25128855}.

\bibitem{mislan}
M.~Mislan.
\emph{Polynomial-Time Recognition and Reconstruction of Unrestricted
1-Dollo Phylogenies via Forced-Clade Closure and Laminar Grafting}.
\href{https://github.com/lixiviant-ai/palomar-one-dollo}{Public proof development},
12 December 2026.

\bibitem{gjs}
M.~R. Garey, D.~S. Johnson, and L.~Stockmeyer.
\emph{Some simplified NP-complete graph problems}.
Theoretical Computer Science \textbf{1}(3) (1976), 237--267.
\href{https://doi.org/10.1016/0304-3975(76)90059-1}{doi:10.1016/0304-3975(76)90059-1}.

\end{thebibliography}
\end{document}